\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
\fi

\usepackage{tikz}
\definecolor{deep}{RGB}{18,78,95}
\definecolor{accent}{RGB}{0,116,105}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Wasserstein radii from mixture queries}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Dimension Threshold for Wasserstein Radii from Mixture Queries},
  pdfkeywords={Wasserstein distance, barycenters, multi-marginal optimal transport, circumradius, mixtures}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\tallbar}{\mathord{\vcenter{\hbox{\scalebox{1}[2.1]{$\vert$}}}}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cJ}{\mathcal J}

\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\bnu}{\boldsymbol{\nu}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\title{A Dimension Threshold for Wasserstein Radii\\ from Mixture Queries}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We ask how well transport costs of mixtures determine the smallest
Wasserstein ball containing $N$ probability measures on $[0,1]^D$.
A query chooses at most $k$ mixtures, each allowed to use all $N$
measures, and returns the minimum expected weighted sum of squared
pair distances over a single joint coupling. We allow all nonnegative
pair weights. For $k/N\to\lambda\in(0,1)$, the worst ratio of squared
radii of two families agreeing on every query tends to $2-\lambda$
when $3\le D=o(N)$ and to a strictly larger explicit function
$\Gamma(\lambda)$ when $D/N\to\infty$. At $\lambda=1/2$ these
limits are $3/2$ and $8/5$. For any fixed ratio between the limits, the least
dimension needed to exceed it is of order $N$. At least one input
must then have exponentially many support points. Both orders are attained simultaneously.
The proof uses a sharp inequality for overlapping sets and a
construction by finite rotations that preserves exact agreement
at every finite stage.
\end{abstract}


\section{Introduction}

Suppose we can blend a collection of probability measures in any
proportions and observe the squared Wasserstein distance between
any two blends. With three blends we can also ask for the minimum
total cost of coupling all three pairs at once. Even when the number
of rows in one such query is half the number of inputs, the complete
set of answers leaves uncertainty about the smallest ball containing
the inputs. We determine how the dimension of the underlying cube
affects that uncertainty.

\lead{Observations}
Write $Q_D=[0,1]^D$, $Z_D=\cP(Q_D)$ for its Borel probability
measures and $\Delta_N$ for the probability vectors on
$[N]=\{1,\ldots,N\}$. For $\bnu=(\nu_1,\ldots,\nu_s)$ define
\begin{equation}\label{eq:joint}
 \cJ_{\bnu}(w)=\min_{X_a\sim\nu_a}
       \E\sum_{1\le a<b\le s} w_{ab}|X_a-X_b|^2,\qquad w_{ab}\ge0 .
\end{equation}
The minimum is over a single joint law. With two rows and unit weight
this is $W_2^2(\nu_1,\nu_2)$. Given $\bmu=(\mu_i)_{i=1}^N$,
put $\mu(\alpha)=\sum_i\alpha_i\mu_i$. The record $\mathcal M_k(\bmu)$
is the function
\[
 (s,\alpha^1,\ldots,\alpha^s,w)\longmapsto
 \cJ_{(\mu(\alpha^1),\ldots,\mu(\alpha^s))}(w),
 \qquad 2\le s\le k,\quad \alpha^a\in\Delta_N .
\]
Throughout, $2\le k\le N$. All row coefficients and weights are
known. Equality of records means pointwise equality for every choice
of these parameters. A single row can use every label. Mixing is
linear in the measures. For example, mixing two different point
masses equally gives a two-point law, while their equally weighted
quadratic barycenter is the point mass at their midpoint.

\lead{The target}
Define the radius and the largest local radius by
\[
 r(\bmu)=\min_{\nu\in Z_D}\max_i W_2(\mu_i,\nu),\qquad
 r_k(\bmu)=\max_{I\subseteq[N],\,1\le |I|\le k}r((\mu_i)_{i\in I}).
\]
Our two worst-case ratios are
\begin{equation}\label{eq:ratios}
 A^{\rm mix}_{N,k}(D)=
 \sup_{\mathcal M_k(\bmu^+)=\mathcal M_k(\bmu^-)}
 \frac{r(\bmu^+)^2}{r(\bmu^-)^2},
 \qquad B_{N,k}(D)=\sup_{\bmu}\frac{r(\bmu)^2}{r_k(\bmu)^2}.
\end{equation}
All families lie in $Z_D^N$, and denominators are positive.
The record determines $r_k$ by Lemma~\ref{lem:variance}, so $A^{\rm mix}\le B$.
Our results show that the two quantities have the same limits
in two dimension regimes. Thus, in the worst case, even all mixture
costs leave as large an asymptotic ratio as one obtains by comparing
a family to its most difficult $k$-element subset.

\subsection{The dimension threshold}

For $0<\lambda<1$ put $b=\lceil1/\lambda\rceil$.
Think of partitioning a unit mass among $b$ groups. Give $f$ of
them mass $\lambda$ each and split the remainder equally among the
other $h=b-f$ groups. For $1\le f<b$ their share is
$y=(1-f\lambda)/h$, and they need a supplement of size
$v=\lambda-y$ to observe mass $\lambda$ each.
Define
\begin{equation}\label{eq:kappa}
 \begin{aligned}
 D_f&=f\lambda^2+h y^2,\qquad
 L_f=\lambda-v(\lambda+hy)^2-(f\lambda-v)\lambda^2-hy^3,\\
 \kappa(\lambda)&=\max_{1\le f<b}\frac{D_f-\lambda^2}{L_f}.
 \end{aligned}
\end{equation}
Here $D_f$ is a sum of squared lengths. Its subscript distinguishes
it from the dimension $D$. Section~\ref{sec:grouping} proves that
$L_f>0$, $0<\kappa\le1$ and only $f=1,b-1$ need be compared.
The high-dimensional limit is
\begin{equation}\label{eq:gamma}
 \Gamma(\lambda)=1+\frac{1-\lambda^2}
                            {1+\kappa(\lambda)\lambda(1-\lambda)} .
\end{equation}
In particular $\Gamma(\lambda)\ge2-\lambda/[1+\lambda(1-\lambda)]
>2-\lambda$.

\begin{theorem}[Dimension threshold]\label{thm:main}
Suppose $k=k_N$ and $k/N\to\lambda\in(0,1)$. For either
$F_{N,k}=A^{\rm mix}_{N,k}$ or $F_{N,k}=B_{N,k}$,
\begin{equation}\label{eq:main}
 \lim_{N\to\infty} F_{N,k}(D)=
 \begin{cases}
  2-\lambda,&3\le D=o(N),\\
  \Gamma(\lambda),&D/N\to\infty .
 \end{cases}
\end{equation}
For each fixed $2-\lambda<t<\Gamma(\lambda)$ there are positive
constants $c,C$ depending only on $\lambda,t$ such that eventually
\begin{equation}\label{eq:threshold}
 cN\le\min\{D:B_{N,k}(D)>t\}
 \le\min\{D:A^{\rm mix}_{N,k}(D)>t\}\le CN .
\end{equation}
Finite atomic measures suffice for all lower bounds.
\end{theorem}

\begin{theorem}[Support of the inputs]\label{thm:support}
Under the hypotheses of Theorem~\ref{thm:main}, fix
$2-\lambda<t<\Gamma(\lambda)$. There are constants $c,C,\delta>0$
depending only on $\lambda,t$ with the following properties for all large $N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In any dimension, if $r^2>t r_k^2>0$, then some input
$\mu_i$ satisfies
\[
 W_2(\mu_i,\nu)>\delta r_k
 \quad\text{for every law $\nu$ on $Q_D$ with }
 |\supp\nu|\le \lfloor e^{cN}\rfloor .
\]
\item In dimension at most $CN$ there are two families with identical
$\mathcal M_k$ and $r_+^2>t r_-^2>0$ in which every input has at most
$e^{CN}$ support points.
\end{enumerate}
\end{theorem}

For two indistinguishable families, $r_k^+=r_k^-\le r_-$, so
part~\textup{(i)} applies to the family of larger radius in part~\textup{(ii)}.
Thus even with no restriction on dimension, the least possible
maximum input support size for this separation is $\exp(\Theta(N))$.
There is no support restriction on the center.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=6.2cm,y=3.3cm,font=\small]
\begin{scope}[shift={(0,-1)}]
\foreach \y in {1,1.5,2}{
 \draw[black!15] (0,\y)--(1,\y);
 \node[left] at (0,\y) {$\y$};}
\foreach \x/\lab in {0/0,0.5/{1/2},1/1}{
 \draw[black!15] (\x,1)--(\x,2);
 \node[below] at (\x,1) {$\lab$};}
\draw[black!70] (0,2)--(0,1)--(1,1);
\draw[deep,dashed,thick] (.05,1.95)--(.98,1.02);
\draw[accent,line width=1.25pt,line join=round] plot coordinates {
(0.0500000,1.9522673) (0.0524866,1.9501175) (0.0526316,1.9498681) (0.0533333,1.9492638) (0.0553851,1.9475049)
(0.0555556,1.9472141) (0.0566667,1.9462652) (0.0586214,1.9446043) (0.0588235,1.9442623) (0.0600000,1.9432662)
(0.0622577,1.9413653) (0.0625000,1.9409594) (0.0633333,1.9402601) (0.0663730,1.9377251) (0.0666667,1.9372385)
(0.0700000,1.9344817) (0.0710678,1.9336047) (0.0714286,1.9330144) (0.0733333,1.9314543) (0.0764732,1.9289025)
(0.0766667,1.9285975) (0.0769231,1.9281768) (0.0800000,1.9256952) (0.0827625,1.9234865) (0.0833333,1.9225806)
(0.0866667,1.9199348) (0.0900000,1.9173144) (0.0901699,1.9171815) (0.0909091,1.9160305) (0.0933333,1.9141382)
(0.0966667,1.9115573) (0.0990195,1.9097498) (0.1000000,1.9082569) (0.1033333,1.9057126) (0.1066667,1.9031910)
(0.1097722,1.9008614) (0.1100000,1.9005396) (0.1111111,1.8988764) (0.1133333,1.8972198) (0.1166667,1.8947524)
(0.1200000,1.8923055) (0.1231056,1.8900435) (0.1233333,1.8897347) (0.1250000,1.8873239) (0.1266667,1.8861176)
(0.1300000,1.8837192) (0.1333333,1.8813394) (0.1366667,1.8789773) (0.1400000,1.8766323) (0.1400549,1.8765938)
(0.1428571,1.8727273) (0.1433333,1.8723947) (0.1466667,1.8700759) (0.1500000,1.8677733) (0.1533333,1.8654862)
(0.1566667,1.8632141) (0.1600000,1.8609563) (0.1622777,1.8594215) (0.1633333,1.8581205) (0.1666667,1.8536585)
(0.1700000,1.8514404) (0.1733333,1.8492353) (0.1766667,1.8470428) (0.1800000,1.8448622) (0.1833333,1.8426929)
(0.1866667,1.8405346) (0.1900000,1.8383867) (0.1925824,1.8367294) (0.1933333,1.8358819) (0.1966667,1.8319032)
(0.2000000,1.8275862) (0.2033333,1.8254902) (0.2066667,1.8234031) (0.2100000,1.8213245) (0.2133333,1.8192538)
(0.2166667,1.8171907) (0.2200000,1.8151345) (0.2233333,1.8130850) (0.2266667,1.8110417) (0.2300000,1.8090040)
(0.2333333,1.8069716) (0.2360680,1.8053080) (0.2366667,1.8046994) (0.2400000,1.8011866) (0.2433333,1.7974702)
(0.2466667,1.7935617) (0.2500000,1.7894737) (0.2533333,1.7875180) (0.2566667,1.7855655) (0.2600000,1.7836161)
(0.2633333,1.7816691) (0.2666667,1.7797242) (0.2700000,1.7777812) (0.2733333,1.7758395) (0.2766667,1.7738988)
(0.2800000,1.7719588) (0.2833333,1.7700191) (0.2866667,1.7680793) (0.2900000,1.7661392) (0.2933333,1.7641984)
(0.2966667,1.7622565) (0.3000000,1.7603133) (0.3027756,1.7586940) (0.3033333,1.7581946) (0.3066667,1.7551441)
(0.3100000,1.7519850) (0.3133333,1.7487221) (0.3166667,1.7453607) (0.3200000,1.7419062) (0.3233333,1.7383643)
(0.3266667,1.7347408) (0.3300000,1.7310416) (0.3333333,1.7272727) (0.3366667,1.7254520) (0.3400000,1.7236261)
(0.3433333,1.7217945) (0.3466667,1.7199572) (0.3500000,1.7181138) (0.3533333,1.7162639) (0.3566667,1.7144075)
(0.3600000,1.7125441) (0.3633333,1.7106735) (0.3666667,1.7087955) (0.3700000,1.7069098) (0.3733333,1.7050161)
(0.3766667,1.7031143) (0.3800000,1.7012040) (0.3833333,1.6992851) (0.3866667,1.6973573) (0.3900000,1.6954203)
(0.3933333,1.6934739) (0.3966667,1.6915180) (0.4000000,1.6895522) (0.4033333,1.6875764) (0.4066667,1.6855904)
(0.4100000,1.6835939) (0.4133333,1.6815866) (0.4142136,1.6810548) (0.4166667,1.6791045) (0.4200000,1.6764083)
(0.4233333,1.6736603) (0.4266667,1.6708619) (0.4300000,1.6680144) (0.4333333,1.6651195) (0.4366667,1.6621787)
(0.4400000,1.6591936) (0.4433333,1.6561660) (0.4466667,1.6530975) (0.4500000,1.6499901) (0.4533333,1.6468455)
(0.4566667,1.6436657) (0.4600000,1.6404525) (0.4633333,1.6372078) (0.4666667,1.6339336) (0.4700000,1.6306320)
(0.4733333,1.6273047) (0.4766667,1.6239539) (0.4800000,1.6205814) (0.4833333,1.6171893) (0.4866667,1.6137794)
(0.4900000,1.6103536) (0.4933333,1.6069139) (0.4966667,1.6034621) (0.5000000,1.6000000) (0.5033333,1.5981219)
(0.5066667,1.5962210) (0.5100000,1.5942972) (0.5133333,1.5923503) (0.5166667,1.5903803) (0.5200000,1.5883871)
(0.5233333,1.5863706) (0.5266667,1.5843306) (0.5300000,1.5822672) (0.5333333,1.5801802) (0.5366667,1.5780695)
(0.5400000,1.5759350) (0.5433333,1.5737766) (0.5466667,1.5715942) (0.5500000,1.5693878) (0.5533333,1.5671571)
(0.5566667,1.5649022) (0.5600000,1.5626230) (0.5633333,1.5603192) (0.5666667,1.5579909) (0.5700000,1.5556379)
(0.5733333,1.5532601) (0.5766667,1.5508574) (0.5800000,1.5484298) (0.5833333,1.5459770) (0.5866667,1.5434991)
(0.5900000,1.5409959) (0.5933333,1.5384672) (0.5966667,1.5359131) (0.6000000,1.5333333) (0.6033333,1.5307279)
(0.6066667,1.5280966) (0.6100000,1.5254393) (0.6133333,1.5227561) (0.6166667,1.5200466) (0.6200000,1.5173109)
(0.6233333,1.5145489) (0.6266667,1.5117603) (0.6300000,1.5089451) (0.6333333,1.5061033) (0.6366667,1.5032346)
(0.6400000,1.5003390) (0.6433333,1.4974163) (0.6466667,1.4944665) (0.6500000,1.4914894) (0.6533333,1.4884848)
(0.6566667,1.4854528) (0.6600000,1.4823932) (0.6633333,1.4793058) (0.6666667,1.4761905) (0.6700000,1.4730472)
(0.6733333,1.4698758) (0.6766667,1.4666762) (0.6800000,1.4634483) (0.6833333,1.4601918) (0.6866667,1.4569068)
(0.6900000,1.4535931) (0.6933333,1.4502505) (0.6966667,1.4468789) (0.7000000,1.4434783) (0.7033333,1.4400484)
(0.7066667,1.4365891) (0.7100000,1.4331004) (0.7133333,1.4295821) (0.7166667,1.4260341) (0.7200000,1.4224561)
(0.7233333,1.4188482) (0.7266667,1.4152102) (0.7300000,1.4115419) (0.7333333,1.4078431) (0.7366667,1.4041139)
(0.7400000,1.4003540) (0.7433333,1.3965633) (0.7466667,1.3927416) (0.7500000,1.3888889) (0.7533333,1.3850049)
(0.7566667,1.3810896) (0.7600000,1.3771429) (0.7633333,1.3731644) (0.7666667,1.3691542) (0.7700000,1.3651121)
(0.7733333,1.3610379) (0.7766667,1.3569315) (0.7800000,1.3527928) (0.7833333,1.3486216) (0.7866667,1.3444177)
(0.7900000,1.3401810) (0.7933333,1.3359114) (0.7966667,1.3316087) (0.8000000,1.3272727) (0.8033333,1.3229034)
(0.8066667,1.3185005) (0.8100000,1.3140639) (0.8133333,1.3095935) (0.8166667,1.3050891) (0.8200000,1.3005505)
(0.8233333,1.2959775) (0.8266667,1.2913701) (0.8300000,1.2867281) (0.8333333,1.2820513) (0.8366667,1.2773395)
(0.8400000,1.2725926) (0.8433333,1.2678104) (0.8466667,1.2629928) (0.8500000,1.2581395) (0.8533333,1.2532505)
(0.8566667,1.2483256) (0.8600000,1.2433645) (0.8633333,1.2383671) (0.8666667,1.2333333) (0.8700000,1.2282629)
(0.8733333,1.2231557) (0.8766667,1.2180115) (0.8800000,1.2128302) (0.8833333,1.2076115) (0.8866667,1.2023554)
(0.8900000,1.1970616) (0.8933333,1.1917300) (0.8966667,1.1863603) (0.9000000,1.1809524) (0.9033333,1.1755061)
(0.9066667,1.1700212) (0.9100000,1.1644976) (0.9133333,1.1589350) (0.9166667,1.1533333) (0.9200000,1.1476923)
(0.9233333,1.1420118) (0.9266667,1.1362915) (0.9300000,1.1305314) (0.9333333,1.1247312) (0.9366667,1.1188907)
(0.9400000,1.1130097) (0.9433333,1.1070881) (0.9466667,1.1011255) (0.9500000,1.0951220) (0.9533333,1.0890771)
(0.9566667,1.0829908) (0.9600000,1.0768627) (0.9633333,1.0706929) (0.9666667,1.0644809) (0.9700000,1.0582266)
(0.9733333,1.0519298) (0.9766667,1.0455903) (0.9800000,1.0392079)};
\draw[black!50] (.5,1.5)--(.5,1.6);
\fill[accent] (.5,1.6) circle (1.65pt) node[above right] {$8/5$};
\fill[deep] (.5,1.5) circle (1.65pt) node[below left] {$3/2$};
\node[deep] at (.5,2.13) {Squared-radius ratios};
\node[deep] at (.5,.77) {Observed fraction $\lambda$};
\end{scope}
\begin{scope}[shift={(1.32,0)},x=5.35cm]
\foreach \y/\lab in {0/{0.88},.5/{0.94},1/{1}}{
 \draw[black!15] (0,\y)--(1,\y);
 \node[left] at (0,\y) {$\lab$};}
\foreach \x/\lab in {0/{1/3},.485281/{\sqrt2-1},1/{1/2}}{
 \draw[black!15] (\x,0)--(\x,1);
 \node[below] at (\x,0) {$\lab$};}
\draw[black!70] (0,1)--(0,0)--(1,0);
\draw[accent,line width=1.25pt,line join=round] plot coordinates {
(0.0000000,1.0000000) (0.0100000,0.9792186) (0.0200000,0.9585406) (0.0300000,0.9379653) (0.0400000,0.9174917)
(0.0500000,0.8971193) (0.0600000,0.8768473) (0.0700000,0.8566749) (0.0800000,0.8366013) (0.0900000,0.8166259)
(0.1000000,0.7967480) (0.1100000,0.7769667) (0.1200000,0.7572816) (0.1300000,0.7376917) (0.1400000,0.7181965)
(0.1500000,0.6987952) (0.1600000,0.6794872) (0.1700000,0.6602718) (0.1800000,0.6411483) (0.1900000,0.6221161)
(0.2000000,0.6031746) (0.2100000,0.5843230) (0.2200000,0.5655608) (0.2300000,0.5468873) (0.2400000,0.5283019)
(0.2500000,0.5098039) (0.2600000,0.4913928) (0.2700000,0.4730679) (0.2800000,0.4548287) (0.2900000,0.4366744)
(0.3000000,0.4186047) (0.3100000,0.4006187) (0.3200000,0.3827160) (0.3300000,0.3648961) (0.3400000,0.3471582)
(0.3500000,0.3295019) (0.3600000,0.3119266) (0.3700000,0.2944317) (0.3800000,0.2770167) (0.3900000,0.2596811)
(0.4000000,0.2424242) (0.4100000,0.2252457) (0.4200000,0.2081448) (0.4300000,0.1911211) (0.4400000,0.1741742)
(0.4500000,0.1573034) (0.4600000,0.1405082) (0.4700000,0.1237882) (0.4800000,0.1071429) (0.4852814,0.0983818)
(0.4900000,0.0995453) (0.5000000,0.1025641) (0.5100000,0.1063277) (0.5200000,0.1108281) (0.5300000,0.1160571)
(0.5400000,0.1220065) (0.5500000,0.1286679) (0.5600000,0.1360325) (0.5700000,0.1440917) (0.5800000,0.1528365)
(0.5900000,0.1622579) (0.6000000,0.1723466) (0.6100000,0.1830934) (0.6200000,0.1944887) (0.6300000,0.2065227)
(0.6400000,0.2191857) (0.6500000,0.2324677) (0.6600000,0.2463586) (0.6700000,0.2608481) (0.6800000,0.2759257)
(0.6900000,0.2915809) (0.7000000,0.3078029) (0.7100000,0.3245810) (0.7200000,0.3419041) (0.7300000,0.3597611)
(0.7400000,0.3781407) (0.7500000,0.3970315) (0.7600000,0.4164221) (0.7700000,0.4363007) (0.7800000,0.4566556)
(0.7900000,0.4774750) (0.8000000,0.4987469) (0.8100000,0.5204591) (0.8200000,0.5425995) (0.8300000,0.5651558)
(0.8400000,0.5881157) (0.8500000,0.6114666) (0.8600000,0.6351961) (0.8700000,0.6592916) (0.8800000,0.6837403)
(0.8900000,0.7085295) (0.9000000,0.7336465) (0.9100000,0.7590783) (0.9200000,0.7848122) (0.9300000,0.8108351)
(0.9400000,0.8371342) (0.9500000,0.8636964) (0.9600000,0.8905088) (0.9700000,0.9175584) (0.9800000,0.9448321)
(0.9900000,0.9723170) (1.0000000,1.0000000)};
\node[deep] at (.5,1.13) {Grouping coefficient $\kappa$};
\node[deep] at (.5,-.23) {Observed fraction $\lambda$};
\node[deep] at (.30,.69) {$f=1$};
\node[deep] at (.77,.69) {$f=2$};
\end{scope}
\end{tikzpicture}
\caption{Left, $\Gamma(\lambda)$ (solid) and $2-\lambda$ (dashed).
Right, the optimizing grouping changes at $\lambda=\sqrt2-1$.
The curve is continuous at the switch.}\label{fig:limits}
\end{figure}

For instance, at $\lambda=1/2$ the two limits are $3/2$ and
$8/5$. Exceeding $1.55$ requires and can be achieved in a dimension
of order $N$. The constants can depend on the target. The two
curves in Figure~\ref{fig:limits} describe different growth regimes
of $D$. They leave open the value at $D/N\to c\in(0,\infty)$.
Proposition~\ref{prop:branches} identifies all corners of the upper
curve.

\subsection{Context and proof strategy}

The center problem with all measures given is studied
algorithmically by Wang et al.~\cite{wang}. The relation to
quadratic barycenters and variance is classical
\cite{ac,pass}. Simultaneous optimality of pair couplings is a
compatibility condition \cite{pz}. Li and Anantharam~\cite{la}
ask how well one coupling can approximate all pair optima.
Here the data contain the optimal \emph{value} for each weight
array, and different queries can have different optimizers.

The author's manuscript \cite{local} considers queries restricted to
subsets of the original labels. Its Theorem~1.2 gives a quantitative
upper bound for $B$ that implies the sublinear-dimensional upper
bound here. We include a shorter asymptotic proof. The realization
of flow costs and the incidence-graph certificate in Sections~3
and~5.2 of \cite{local} also enter our three-dimensional example.
Extending the construction to mixtures requires preserving a
continuum of flow problems with the same graph and masses.
Section~\ref{sec:low} shows how to replace a common meeting point
using at most $s$ terminals for $s$ query rows in each term of a convex
decomposition. We use the subdivision method associated with
Wasserstein embeddings in three dimensions \cite{ann} to preserve
the \emph{joint} costs.

For orbit measures, the two-row case is related to the isometric
lift of quotient measures \cite[Theorem~3.2]{gkms}.
Invariant optimal plans are studied in \cite{moameni}, and
Zolotov~\cite{zol} relates finite metric embeddings to flat spaces
and Wasserstein spaces. The multi-row reduction below is an
elementary consequence of averaging. It computes the unrestricted
transport cost on the mixtures in this special setting.
For comparison, the mixture metric of Delon and Desolneux~\cite{dd}
uses a restriction on admissible transport plans for Gaussian mixtures.

The main issue in high dimension is quantitative. We identify a
sharp inequality for overlapping sets and use it twice. It bounds
the correlations needed to glue local couplings, and it determines
a penalty that enforces a large global cost for integer flows.
Section~\ref{sec:linear} realizes the construction in $O(N)$
coordinates. The period of the rotations is fixed independently
of $N$. This both preserves exact local minima and controls the
number of atoms.

For the converse support bound we use Johnson--Lindenstrauss
dimension reduction on the union of the input supports \cite{jl}.
Izzo, Silwal and Zhou \cite{isz} study projection for barycenters
with a support constraint and give lower bounds for random projections
preserving transport costs. Here a projection need only preserve a strict
gap between two radii of the same family. This allows us to bound
the number of sites needed to approximate the inputs themselves.

The example in Section~\ref{sec:square} illustrates the loss of
information with four labels. Sections~\ref{sec:sample}
and~\ref{sec:low} establish the first limit. Sections~\ref{sec:grouping}--\ref{sec:linear}
give the sharp dimension-free bound and its realization.
Section~\ref{sec:end} proves both threshold statements.

\section{From observations to a radius}\label{sec:obs}

For $p\in\Delta_N$ let $\cV(p)=\cJ_{\bmu}((p_i p_j)_{i<j})$.
Compactness gives the minima below. In particular $W_2$ metrizes
weak convergence on the cube, and the constraints fixing the
marginals are closed.
\begin{lemma}\label{lem:variance}
We have
\begin{equation}\label{eq:variance}
 \cV(p)=\min_{\nu\in Z_D}\sum_i p_iW_2^2(\mu_i,\nu),\qquad
 r^2=\max_{p\in\Delta_N}\cV(p),\qquad
 r_k^2=\max_{|\supp p|\le k}\cV(p).
\end{equation}
Consequently $1\le A^{\rm mix}_{N,k}(D)\le B_{N,k}(D)\le4$.
\end{lemma}
\begin{proof}
For points $x_i$ with mean $\bar x=\sum_i p_i x_i$,
\[
 \sum_i p_i|x_i-y|^2
 =\sum_{i<j}p_i p_j |x_i-x_j|^2+|\bar x-y|^2 .
\]
Apply this first to a joint optimizer with $y=\bar x$, then to
optimal couplings to a common random center, joined conditionally
on that center. This gives both inequalities in the first identity.

The set of vectors dominating some
$(W_2^2(\mu_i,\nu))_{i=1}^N$ coordinatewise is closed by compactness
and convex by mixing couplings. For $u<r^2$ it excludes $u\ind$.
Strict separation from this point gives a nonnegative normal
since the set is closed under upward translation. Normalize the
normal to a probability vector $p$. Then $\cV(p)>u$.
The opposite bound follows by testing an optimal center, and
$\cV$ is continuous as a minimum of uniformly bounded linear
forms on the simplex. Applying the same argument to subfamilies
gives the last identity. Pure rows therefore determine $r_k$.
Equal records imply $r_+\le\sqrt{B_{N,k}(D)}r_-$, and taking one
input as center gives $r\le2r_k$.
\end{proof}

\begin{proposition}[Exact mixture costs on orbits]\label{prop:orbit}
Let the $\mu_i$ be uniform measures on orbits of one finite
group of Euclidean isometries. For $I=(i_1,\ldots,i_s)$ write
$\cJ_I$ for the cost on those rows, allowing repetitions. Then
\begin{equation}\label{eq:orbit}
 \cJ_{(\mu(\alpha^a))_{a=1}^s}(w)=
 \min_{\pi\in\Pi(\alpha^1,\ldots,\alpha^s)}
                  \sum_{I\in[N]^s}\pi(I)\cJ_I(w),
\end{equation}
where $\Pi$ denotes the joint laws of the labels with the given
marginals. In particular, two such families, possibly with different
groups, have identical $\mathcal M_k$ if they have the same
pairwise distances and every subset of at most $k$ labels in
each admits a joint coupling attaining all pairwise minima.
\end{proposition}
\begin{proof}
For fixed labels, minimize the pointwise cost over one point in
each orbit. Apply a common uniform group element to a minimizing
tuple. This gives the desired orbit laws and proves that the
pointwise minimum equals $\cJ_I(w)$. Sampling $I$ first gives the
upper bound. Conversely, for any coupling of the mixtures attach
label $i$ to row $a$ at $x$ with conditional probability
$\alpha_i^a\mu_i(\{x\})/\mu(\alpha^a)(\{x\})$ on its support.
The resulting tuple belongs to the product of the indicated orbits
and its cost dominates their pointwise minimum. Integrating gives
the lower bound, even for coincident orbits. Under the final
hypothesis copy any repeated row to obtain
$\cJ_I(w)=\sum_{a<b}w_{ab}W_2^2(\mu_{i_a},\mu_{i_b})$ for $s\le k$.
\end{proof}

\lead{Why the hypothesis matters}
On the line take $\delta_0,\delta_1$ and
$\frac12(\delta_0+\delta_1)$ as the original rows. The equal
mixture of the first two and the pure third row have distance
zero. A label coupling in \eqref{eq:orbit} would give squared
cost $1/2$. 

\subsection{Four labels and every three-row query}\label{sec:square}

Write $e_1,\ldots,e_4$ for the coordinate vectors in $\R^4$ and
$e_5=e_1$. Take $\bmu^-$ to consist of point masses at
$u_i=e_i+e_{i+1}$. For $\bmu^+$ take uniform measures on
$\{v_i,-v_i\}$ with $v_i=u_i$ for $i=1,2,3$ and $v_4=e_4-e_1$.
We work before a common translation and scaling into the cube.

In either family the minimum squared distance is two on the
cycle edges and four on the diagonals. For the signed points, an
edge of positive inner product requires equal signs and an edge
of negative inner product requires opposite signs. Every proper
subset meets all these requirements simultaneously. Thus
Proposition~\ref{prop:orbit} gives identical records even when
each of three rows uses all four labels.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \off/\name in {0/{Point masses},6.35/{Antipodal pairs}}{
\begin{scope}[shift={(\off,0)}]
\node[deep] at (1.45,2.2) {\name};
\draw[black!35,densely dashed] (0,0)--(2.9,1.45) (0,1.45)--(2.9,0);
\draw[very thick,accent] (0,1.45)--(2.9,1.45)--(2.9,0)--(0,0);
\foreach \x/\y/\i in {0/1.45/1,2.9/1.45/2,2.9/0/3,0/0/4}{
\node[circle,draw=deep,fill=white,inner sep=2.4pt] at (\x,\y) {$\i$};}
\end{scope}}
\draw[very thick,accent] (0,.2)--(0,1.25);
\draw[very thick,deep,dashed] (6.35,.2)--(6.35,1.25);
\node[left,deep] at (6.35,.725) {opposite};
\node[right,accent] at (9.25,.725) {equal};
\end{tikzpicture}
\caption{Only the cycle edges constrain signs. The four constraints are inconsistent.}\label{fig:four}
\end{figure}

A sign violation costs four. Any edge can be the sole violation,
so $\cV_+(p)=\cV_-(p)+4\min_i p_i p_{i+1}$, with
cyclic indices. Both functions are concave by \eqref{eq:variance} and cyclically invariant,
so uniform weights maximize both by averaging shifts. The six pair
minima sum to $16$. Hence $r_-^2=1$ and $r_+^2=20/16=5/4$.

\section{Sampling a local coupling}\label{sec:sample}

Both upper bounds use the sampling argument of \cite[Section~6]{local}.
We need only its asymptotic form. Choose a local coupling,
then view one coordinate as the origin. The problem is to restore
the missing marginals while keeping enough of the variance explained
by the local mean.

\begin{lemma}[A reference label]\label{lem:sample}
Suppose $k/N\to\lambda\in(0,1)$. To bound $r^2/r_k^2$ from above
we may work with finite laws and use units in which $r_k=1$.
Fix $0<a<\lambda$. For any $m\to\infty$ with $m=o(N)$, we may
use $M=N+o(N)$ labels, including copies, and maximizing weights $p$
with $\delta=\max_i p_i\le1/m$.

For every nonempty $S\subseteq[M]$ fix a coupling
$(X_i^S)_{i\in S}$ of its rows with $\E|X_i^S-X_l^S|^2\le16$.
These couplings can be chosen so that the following holds.
Draw $j$ with probabilities $p_j$ and $X_j\sim\mu_j$. Form $S$ by
including $j$ and independently including each other index with
probability $a$. Sample the fixed coupling given $X_j^S=X_j$.
Put $q_j=1$, $q_i=\ind_{i\in S}/a$ for $i\ne j$,
$Y_i=X_i^S-X_j$ on $S$ and $Y_i=0$ off $S$. Then
\begin{equation}\label{eq:ph}
 Z=\sum_i p_iq_iY_i,\qquad
 H=\E|Z|^2\le1+o(1),\qquad P=\E\sum_i p_iq_i|Y_i|^2=2H+o(1).
\end{equation}
The errors are uniform in the input laws and the dimension.
\end{lemma}

\begin{proof}
Approximating every law within $\eta$ in $W_2$ changes each radius by
at most $\eta$. For a positive denominator take $\eta/r_k\to0$.
This approximation is used only for a single family's radius bound.
Replace label $i$ of a maximizer in \eqref{eq:variance} by
$\max(1,\lceil mp_i\rceil)$ equally weighted copies of itself.
The total number is at most $N+m$. The center formulation preserves
the value, and repetitions preserve every maximum over at most $k$ rows.

For $|S|\le k$, couple the rows optimally to one common center of
radius at most one, conditionally independently given the center.
For larger sets take one member as center, using the pairwise
distance bound $2$. With $s=\sum_{i\in S}p_i$, this gives
\[
 v_S=s^{-2}\sum_{i<l,\ i,l\in S}p_i p_l\E|X_i^S-X_l^S|^2
 \le 1+3\ind_{|S|>k}
\]
by the Euclidean variance identity, with $v_S=0$ if $s=0$.
The $L^2$ triangle inequality through the center gives the stated
pair bound.
Use the same law for every reference in a given set.

Write $\E_0$ for independent inclusion of \emph{all} indices at rate
$a$. Relative to this experiment, the weight of $(j,S)$ is
$p_j\ind_{j\in S}/a$. Integrating over $X_j$ restores the coupling.
Summing over references yields
\[
 P=2a^{-2}\E_0[s^2v_S],\qquad H=a^{-3}\E_0[s^3v_S].
\]
Indeed, the first identity counts ordered pairs, and the second uses
$\sum_{j\in S}p_j|\sum_{i\in S}p_i(x_i-x_j)|^2
=s\sum_{i<l,\ i,l\in S}p_i p_l|x_i-x_l|^2$.
Now $\E_0s=a$, $\operatorname{Var}_0 s\le\delta$, and
$\Prob_0(|S|>k)=o(1)$ by Chebyshev's inequality since $k/M\to\lambda>a$.
The bounds follow from $0\le v_S\le4$.
\end{proof}

\subsection{Preserving marginal laws in small dimension}

A likely cell of values of $Z$ carries little information about
the inclusion of most rows. Rare values require separate care.
Their total probability may be small even when they account for
almost all of $H$.

\begin{lemma}\label{lem:glue}
Fix $a\in(0,1)$ and take $q_i$ as in Lemma~\ref{lem:sample} with
$j$ fixed. On any finite extension of this probability space let
$Y_i$ be arbitrary vectors in $\R^D$. Use $Z,P,H$ as in
\eqref{eq:ph}, now with $j$ fixed and without the estimates there.
If $\delta D\to0$, there exist jointly distributed $Y'_i,U$ with
\[
 \Prob(Y'_i\in E)=\E[q_i\ind_{Y_i\in E}],\qquad
 \E\sum_i p_i |Y'_i-U|^2\le P-aH+o(1)P.
\]
The error coefficient depends only on $a$ and $\delta D$.
\end{lemma}

\begin{proof}
For $P=0$ take $U=0$ and the prescribed marginals. Otherwise rescale
to $P=1$. Then $H\le1/a$ since $\sum p_iq_i\le1/a$.
It suffices to secure a saving
$2\E\ip{U}{\sum_i p_iY'_i}-\E|U|^2$ of at least $aH-o(1)$.

Fix a small $h>0$. Cover the ball $|Z|\le1/h$ by
$L\le(1+2/h^2)^D$ balls of radius $h$, by packing disjoint
half-radius balls around a maximal separated set. Assign each point
to the first covering ball. Put the cells of probability below
$h^2/L$ and all outside outcomes into $T$. Write $t=\Prob(T)$,
$H_T=\E[\ind_T|Z|^2]$. For the remaining cells $b$ let
$\rho_b=\Prob(b)$, $g_b=\E[Z\mid b]$, $u_{ib}=\E[q_i\mid b]$. Then
\[
 t\le(1+1/a)h^2,\qquad H-H_T-h^2\le G:=\sum_b\rho_b|g_b|^2\le H .
\]
For fixed $h$ we have uniformly on these cells
\begin{equation}\label{eq:information}
 \sum_i p_i|u_{ib}-1|
 \le\left(\frac{\delta\log(1/\rho_b)}{2a^2}\right)^{1/2}
 \le C_{a,h}\sqrt{\delta D}=:\xi .
\end{equation}
Indeed the conditional law of the independent indicators given $b$
has density at most $1/\rho_b$ relative to their product law.
Its relative entropy is thus at most $\log(1/\rho_b)$ and dominates
the sum of the one-coordinate relative entropies. The difference is
the nonnegative relative entropy from the product of conditional
marginals. For $i\ne j$, Bernoulli relative entropy at $a u_{ib}$
relative to $a$ is at least $2a^2(u_{ib}-1)^2$ by its second
derivative bound $4$. Apply Cauchy--Schwarz and $p_i\le\delta$.

\lead{The exceptional mass}
Use the original outcomes on $T$ with probability multiplied by
$1/a$, and take $U=aZ$ there. Retain each row with probability
$aq_i$. Its retained mass is $r_i=\E[q_i\ind_T]$, with exactly the
required law on this part. Fill the shortfall $t/a-r_i$ from the
row's remaining law, removing the fraction
$\theta_i=(t/a-r_i)/(1-r_i)=O_a(t)$ uniformly from that law.
Here $h$ is small enough that $t/a<1/2$. The integral of $|U|^2$
and that of the inner product from retained values are both $aH_T$.
The fillers have weighted second moment $O_a(t)$, so the saving on
this part is at least $aH_T-O_a(h)$.

\lead{The common cells}
Row $i$ has masses $m_{ib}=(1-\theta_i)\rho_bu_{ib}$ left.
Give cell $b$ target mass $w_b=c\rho_b$ for every row, where
$c=(1-t/a)/(1-t)$. The totals match. Keep $\min(m_{ib},w_b)$ in
place, splitting independently of the row value, and move the
surplus to deficits in any way. Sample rows conditionally on their
new cell and put $U=g_b$ there. Before filler removal, the weighted
inner-product integral on these cells was $G$. Filler removal
changes it by $O_a(t)$ by Cauchy--Schwarz, since
$\sum_{i,b}p_i\rho_bu_{ib}|g_b|^2\le G/a$.
For the moved mass, \eqref{eq:information} gives
\[
 \sum_{i,b}p_i|m_{ib}-w_b|\,|g_b|^2\le(\xi+O_a(t))G .
\]
This sum counts the squared norms of both the old and new cell means
on the moved mass. The moved values have weighted second moment at
most one. Thus the change in inner product is bounded by the square
root of twice the displayed bound. The integral of $|U|^2$ here
is $cG\le G$. Combining both parts gives a saving of at least
$aH_T+G-O_a(h+\sqrt{\xi})$. Since $G\ge H-H_T-h^2$, the first two terms are at least
$aH-ah^2$. First let $\delta D\to0$, then
$h\downarrow0$. This gives the asserted uniform estimate.
\end{proof}

\begin{theorem}\label{thm:small}
If $D=o(N)$ and $k/N\to\lambda\in(0,1)$, then
$\limsup B_{N,k}(D)\le2-\lambda$.
\end{theorem}
\begin{proof}
Take $m=\sqrt{ND}$ in Lemma~\ref{lem:sample}.
Apply Lemma~\ref{lem:glue} conditionally on $j,X_j$, so that its
error bound holds uniformly. After averaging, $X_j+Y'_i$ has law
$\mu_i$ because the factor $q_i$ compensates for inclusion and
averaging over $X_j$ restores the law on each $S$ containing $i,j$.
Project $X_j+U$ onto the rescaled cube to get a common center.
Hence $r^2=\cV(p)\le P-aH+o(1)P\le2-a+o(1)$. Let $a\uparrow\lambda$.
\end{proof}

\section{Mixtures in dimension three}\label{sec:low}

\begin{theorem}\label{thm:low}
For $D\ge3$ and $2\le k\le N$,
\[
                   A^{\rm mix}_{N,k}(D)\ge 2-k/N .
\]
Finite atomic inputs suffice for this lower bound.
\end{theorem}

The idea is to give every $k$ terminals a nearby meeting point and
then add a meeting point for all $N$. A mixture can use all terminals,
so it is essential to bound the number of \emph{rows} needed to
detect this addition.

\subsection{Replacing a common meeting point}

Give the edges of a finite connected graph $G$ arbitrary orientations
and positive lengths $\ell_e$. A real flow $f$ has divergence $\dv f$
given by net outflow and cost $\norm{f}_\ell=\sum_e\ell_e|f(e)|$.
For zero-sum vertex vectors $b_1,\ldots,b_s$ set
\[
 \cF_G(b_1,\ldots,b_s;w)=
 \min_{\dv f_a=b_a}\sum_{a<b}w_{ab}\norm{f_a-f_b}_\ell ,
 \qquad w_{ab}\ge0 .
\]
These minima are finite linear programs after introducing upper
bounds for absolute values.

\begin{lemma}\label{lem:hub}
Let $u_1,\ldots,u_N$ be distinct terminals in $G$. Suppose every
set of at most $k$ terminals can reach some common vertex by paths
of length at most $L$ each. Attach a new vertex $z$ by edges of
length $L$ to all terminals. For $s\le k$ this leaves $\cF_G$
unchanged for all $b_a$ extended by zero at $z$.
\end{lemma}

\begin{proof}
The old flows remain feasible. To remove the new edges from any
solution, form $x_i\in\R^s$ from the flows on $u_i\to z$ in the
$s$ rows. Then $\sum_i x_i=0$. In $\R^s/\langle\ind\rangle$,
where $\ind$ is the all-ones vector, denote the class of $x_i$
by $[x_i]$. Consider the polytope
\[
       c_i\ge0,\qquad \sum_i c_i=N,\qquad
       \sum_i c_i[x_i]=0.
\]
The all-ones coefficient vector belongs to it. At any vertex $c$,
at most $s$ coefficients are positive, since the equalities have
rank at most $s$ and a dependence on the support permits a
two-sided perturbation.

For this vertex send the vector $c_ix_i$ along each selected path
from $u_i$ to the meeting point. The sum arriving there is constant
across rows. Forward this sum to a fixed old vertex $o$, at zero
cost in all row differences. The added cost for rows $a,b$ is at
most $L\sum_i c_i|x_{ia}-x_{ib}|$. Take a convex combination of
these routings with mean coefficient vector $(1,\ldots,1)$.
The net delivery at $o$ vanishes because $\sum_i x_i=0$. This
replacement therefore has the required divergences, and the
triangle inequality bounds each increase by the corresponding
cost of the deleted edges.
\end{proof}

\subsection{One atomic realization for a continuum of queries}

For a probability vector $\alpha$ on the terminals write
$b(\alpha)=\sum_i\alpha_i\delta_{u_i}-\delta_o$. We need a
single placement and a single choice of masses for every row in
this simplex. We adapt the flow realization of
\cite[Section~3]{local}, using the subdivision idea of Andoni,
Naor and Neiman \cite{ann}. The extra uniformity comes from a
bound on the vertices of a family of linear programs.

\begin{lemma}\label{lem:simplex}
Suppose $G$ is simple and has maximum degree at most three.
For each finite row bound $P\ge2$ there are finite atomic laws
$\mu_i$ on $[0,1]^3$ and a constant $\gamma>0$ such that, writing
$\mu(\alpha)=\sum_i\alpha_i\mu_i$, we have
\begin{equation}\label{eq:simplex}
 \cJ_{(\mu(\alpha^a))_{a=1}^s}(w)
   =\gamma\cF_G\big((b(\alpha^a))_{a=1}^s;w\big)
\end{equation}
for every $2\le s\le P$, all probability vectors $\alpha^a$
and all nonnegative weights. The map $\alpha\mapsto\mu(\alpha)$
is injective. Finitely many graphs can use the same $\gamma$.
\end{lemma}

\begin{proof}
\lead{Uniform bound for optimal flows}
Fix row one to the flow of its prescribed divergence on a spanning
tree, which is linear in the divergence. This is permissible by
subtracting the same circulation from every row. Add variables
$t_{abe}\ge\pm(f_a(e)-f_b(e))$ and minimize their weighted sum
with coefficients $w_{ab}\ell_e$. The feasible polyhedron has
no lines, since a line would fix every $t_{abe}$ and every flow
difference, hence every row. A minimum occurs at a vertex.
Indeed, from a nonvertex minimizer one can move in a nonzero
direction preserving the active equalities. The objective stays
constant and at least one direction reaches a new independent
constraint. Each vertex comes from a full-rank system with a
fixed matrix and a right-hand side affine in the mixture vectors.
There are finitely many systems for $s\le P$, and the parameters
range over compact simplices. Thus some integer $U\ge1$ bounds
all absolute entries of an optimal flow array uniformly in the
mixtures and weights.

\lead{A geometric subdivision}
Draw vertex $j$ at $(10j,0,0)$ with up to three exits at offsets
$(\pm1,0,0)$ and $(0,1,0)$. Assign each edge a different positive
height. Raise both its exits vertically to that height, proceed
parallel to the $y$-axis to $y=3$, then join along the $x$-axis.
The exits have distinct $x$ coordinates, so only intended
intersections occur. All local angles are at least $\pi/2$.

Split $\ell_e$ into positive shares for its straight segments.
On a segment of Euclidean length $a$ with share $l$ use positive
steps whose squared lengths sum to $hl$, for a common small $h>0$.
Indeed, with $q=\lceil a^2/(hl)\rceil\ge2$ equal steps this sum
is $a^2/q$. Shrinking one step to zero and distributing the
remainder equally brings it to $a^2/(q-1)>hl$. Denote the
subdivision by $G_h$, with squared step lengths as edge costs.

Given $s\le P$ vertices $y_a$ of $G_h$, unit flows $P_a$ from
$y_a$ to $o$ can be chosen with
\begin{equation}\label{eq:lowroutes}
               \norm{P_a-P_b}_h\le |y_a-y_b|^2 .
\end{equation}
To see this, take a Lebesgue number $\rho>0$ of a cover of the
compact drawing by open portions of segments or stars, before
subdivision. Connect entries at distance below $\rho/(2P)$.
Each connected component fits in one portion. Route within that
tree to one representative, followed by a common simple route to
$o$. Within a component, a difference costs at most the squared
chord length by the angle condition and
$\sum_j a_j^2\le(\sum_j a_j)^2$ on each arm for positive steps.
Across components, two routes together cost at most
$4h\sum_e\ell_e$, which we choose below $(\rho/(2P))^2$.

\lead{Exact transport costs}
Extend divergences by zero to subdivision vertices. Put
$B=3U+1$ and $M=B|V(G_h)|$. Before scaling into the cube use mass
$(B+b(\alpha)(v))/M$ at each $v$. This gives an injective affine
map of the simplex. For any joint law of the resulting rows,
use \eqref{eq:lowroutes} on each tuple and take $M\E P_a$.
Its divergence is $B\ind+b(\alpha^a)-M\delta_o$.
Subtract a common flow of divergence $B\ind-M\delta_o$.
The remaining flows are constant along each original edge, and
the corresponding flows $f_a$ on $G$ satisfy
\[
 h\norm{f_a-f_b}_\ell\le M\E|y_a-y_b|^2 .
\]

Conversely copy a bounded optimal array onto all steps of its
respective edges. On each step $x\to y$ carrying row values $d_a$,
use Lebesgue mass on $[-U,U]$ and put row $a$ at $x$ for $t<d_a$
and at $y$ otherwise. The mass separating rows $a,b$ is
$|d_a-d_b|$. In the sum of these measures over steps, row $a$
has mass $U\deg_{G_h}(v)+b(\alpha^a)(v)$ at $v$.
Add $B-U\deg_{G_h}(v)$ on each constant tuple $(v,\ldots,v)$
and divide by $M$. This realizes simultaneous pair costs
$h\norm{f_a-f_b}_\ell/M$. A similarity into the cube of ratio
$\sigma$ gives \eqref{eq:simplex} with $\gamma=\sigma^2h/M$.
Decreasing the ratios if needed equalizes finitely many scales.
\end{proof}

\subsection{A certificate for the full set of terminals}

\begin{proof}[Proof of Theorem~\ref{thm:low}]
The case $k=N$ follows by using the same nonconstant family twice.
For $k<N$ we first recall the graph and dual certificate of
\cite[Section~5.2]{local}. Join each terminal $j\in[N]$ to every $k$-set $S$
containing it by a unit edge oriented toward $S$. With row $i$
of divergence $\delta_i-\delta_o$ and $a=2-k/N$, assign potentials
\[
  u_i(j)=a(N\ind_{i=j}-1),\qquad
  u_i(S)=(1-1/N)(N\ind_{i\in S}-k).
\]
On $j\to S$ order the indices in decreasing blocks
$\{j\}\succ S^c\succ S\setminus\{j\}$.
The values of $u_i(j)-u_i(S)$ are $N-1,k-2,-(N-k+1)$ in these
blocks, equal to the number strictly below minus the number
strictly above. Thus for the edge flows $z_i$,
\[
  \sum_i (u_i(j)-u_i(S))z_i
      =\sum_{i\succ l}(z_i-z_l)\le\sum_{i<l}|z_i-z_l| .
\]
Sum over edges and use divergence. Since $\sum_i u_i(o)=0$,
the left side sums to $Na(N-1)$. Uniform weights $w_{il}=1/N^2$
therefore give cost at least $(1-1/N)a$.

For $\varepsilon>0$, replace every vertex by a rooted binary
tree with a leaf for each incident edge. Keep the unit edges
between leaves and choose short tree edges so every root-to-leaf
length is at most $\varepsilon/2$. Mark the old terminal roots.
In this graph $G^+$ the uniform lower bound persists by contraction.
Any $k$ terminals can reach a common set root within $1+\varepsilon$.
Add the hub of Lemma~\ref{lem:hub} with $L=1+\varepsilon$,
then expand it into a binary tree of depth in length at most
$\varepsilon$, retaining each attachment length $L$. Call this
graph $G^-$. Both graphs have maximum degree three.
For $s\le k$, contracting the hub tree can only lower the cost
and ignoring all added edges can only raise it. The two bounds
agree by Lemma~\ref{lem:hub}, including for divergences of
mixtures supported on all $N$ labels.

Apply Lemma~\ref{lem:simplex} with $P=N$ and a common scale.
All mixed observations with at most $k$ rows agree exactly. In $G^-$ route every
terminal to the new tree root and then by a common path to $o$.
Each flow difference costs at most $2(1+2\varepsilon)$.
By \eqref{eq:variance}, using $\sum_{i<j}p_ip_j\le(1-1/N)/2$,
\[
 r_+^2\ge\gamma(1-1/N)(2-k/N),\qquad
 0<r_-^2\le\gamma(1-1/N)(1+2\varepsilon).
\]
Let $\varepsilon\downarrow0$ at fixed $N,k$. Adding zero
coordinates preserves every joint cost and hence both radii.
\end{proof}

\begin{corollary}[One additional row]\label{cor:one-row}
For $2\le k<N$, the same two families in dimension three can agree
on all mixed queries with at most $k$ rows and disagree on the
uniform pure query on \emph{every} subset of size greater than $k$.
\end{corollary}
\begin{proof}
Choose $2\varepsilon<1/(k+1)$. Take any $T$ of size $q>k$ and
weights $1/q^2$ on its pairs. After contracting the trees in $G^+$,
map each terminal outside $T$ to one fixed member of $T$ and keep
$T$ fixed. Map each set vertex to a $k$-subset of $T$ containing
the images of its elements. Every edge maps to an incidence edge,
and summing flows over preimages contracts the $\ell_1$ norm.
Divergence is pushed forward as well, with a common image of the
root. Thus the certificate with $q$ in place of $N$ bounds the
first cost from below by $\gamma(1-1/q)(2-k/q)$. The second cost
is at most $\gamma(1-1/q)(1+2\varepsilon)$ by the hub routes.
Since $1-k/q\ge1/(k+1)$ the gap is strict for all $T$ at once.
\end{proof}

\section{A sharp inequality for overlapping sets}\label{sec:grouping}

A group will use one set of labels to construct a coupling and retain
the result for a possibly smaller set. To describe these two roles,
fix $0<\alpha<1$. Take finitely many measurable sets $S_i\subset[0,1]$
of length $\alpha$ and a measurable partition $(A_i)$ with
$A_i\subseteq S_i$. We call this a grouping. Define
\[
 m_i=|A_i|,\qquad q=\sum_i m_i\ind_{S_i},\qquad
 D_*=\sum_i m_i^2,\qquad L=\int_0^1 q(1-q).
\]
Thus $q(x)$ is the probability of covering $x$ when a group is chosen
according to the assigned shares $m_i$. Let $m(x)=m_i$ on $A_i$.
Since $m(x)\le q(x)$, $m(x)\le\alpha$ and $\int q=\alpha$,
\begin{equation}\label{eq:elementary-cover}
 L\ge\int m(x)(1-q(x))\,dx\ge D_*-\alpha^2.
\end{equation}

Use the parameters in \eqref{eq:kappa} at $\alpha$.
Partition the interval into $f$ full parts of length $\alpha$ and
$h$ residual parts of length $y$. Each full group uses its own part.
Each residual group adds the same supplement of length $v$, taken
equally from the full parts. Then $q$ equals $\alpha+hy$ on the
supplement, $\alpha$ on the remaining full parts, and $y$ on the
residual parts. This gives $D_*=D_f$ and $L=L_f$. In particular,
$L_f\ge D_f-\alpha^2>0$ and $0<\kappa(\alpha)\le1$.

\begin{proposition}[Two extremal groupings]\label{prop:branches}
Let $p=\lceil1/\alpha\rceil-1$. In \eqref{eq:kappa} one can take
$f=1$ or $f=p$, respectively, in the two cases
\begin{equation}\label{eq:branches}
\kappa(\alpha)=
\begin{cases}
 \dfrac{p}{(p+1)\alpha+p-1},&\alpha^2+p\alpha\le1,\\[5pt]
 \dfrac{1-2p\alpha+(p^2+p-1)\alpha^2}
 {\alpha[2-2(p+1)\alpha+p(p+1)\alpha^2]},&\alpha^2+p\alpha>1.
\end{cases}
\end{equation}
Both $\kappa$ and $\Gamma$ are continuous on $(0,1)$. For each
function the set of points of nondifferentiability is exactly
\[
  \bigcup_{j=2}^\infty
     \left\{\frac1j,\ \frac{\sqrt{j^2+4}-j}{2}\right\}.
\]
In particular, $\kappa'_-(1/j)=j$ and
$\kappa'_+(1/j)=-j/(j-1)$ for every integer $j\ge2$.
\end{proposition}

\begin{proof}
Put $b=p+1$, $d=b\alpha-1$, $X_h=D_{b-h}-\alpha^2$ and
$Y_h=L_{b-h}$. Substituting $y=\alpha-d/h$ yields
\[
\begin{aligned}
 X_h&=p\alpha^2-2\alpha d+d^2/h,\\
 Y_h&=\alpha(1-\alpha)+2\alpha d^2-h\alpha^2d
                  -(\alpha+d)d^2/h+d^3/h^2 .
\end{aligned}
\]
For real $h\in[1,p]$ and $\kappa=\kappa(\alpha)$,
\[
 \frac{d^2}{dh^2}(X_h-\kappa Y_h)
   =\frac{2d^2}{h^3}\big(1+\kappa(\alpha+d)-3\kappa d/h\big)\ge0
\]
because $0\le d<\alpha<1$ and $\kappa\le1$. The maximum over
integer $h$ is zero and is attained at an endpoint. Now
\[
 X_1Y_p-X_pY_1=
 \frac{(p-1)(1-\alpha)^2}{p^2}
 ((p+1)\alpha-1)(\alpha^2+p\alpha-1).
\]
This gives \eqref{eq:branches} by substitution. For $p\ge2$ the
last factor has a simple zero inside $(1/(p+1),1/p)$ and all other
factors there are strictly positive. Thus the two quotients have
different derivatives at the crossing. For $p=1$ both branches
equal $1/(2\alpha)$.

At $\alpha=1/j$, $j\ge2$, equal parts give $\kappa=1$.
Immediately to the left the second branch with $p=j$ applies.
Its numerator and denominator both tend to $(j-1)/j^2$ and their
derivatives tend to $2(j-1)/j$ and $(j-1)/j$, respectively.
Thus the left derivative of the quotient is $j$. Immediately to
the right the first branch with $p=j-1$ is
$(j-1)/(j\alpha+j-2)$, with value $1$ at the endpoint and right
derivative $-j/(j-1)$. The rational expressions are analytic on
the remaining open intervals. Finally, in \eqref{eq:gamma} the
partial derivative with respect to $\kappa$ is
$-(1-\alpha^2)\alpha(1-\alpha)/(1+\kappa\alpha(1-\alpha))^2$,
which never vanishes on $(0,1)$. Hence every derivative jump of
$\kappa$ gives one of $\Gamma$ as well.
\end{proof}

\begin{lemma}[Covering inequality]\label{lem:cover}
Every grouping of sets of length $\alpha$ satisfies
\begin{equation}\label{eq:cover}
 \sum_i m_i^2-\alpha^2\le\kappa(\alpha)\int_0^1 q(1-q).
\end{equation}
The constant is optimal even for partitions and sets made from
finitely many intervals.
\end{lemma}

\begin{proof}
The groupings realizing \eqref{eq:kappa} give sharpness. Set
$c=1/\kappa(\alpha)\ge1$. We bound $F=c(D_*-\alpha^2)-L$ from above.

\lead{Nesting the supplements}
For fixed $S_i$, $F$ is convex in the shares, since
$-L=\int q^2-\alpha$ on the simplex. Order the indices by decreasing
components of the gradient of $F$ at the current shares, breaking ties
consistently. Reassign each $x$ to the first set containing it.
The scalar product of the change in shares with the gradient is
nonnegative, by integration pointwise. Convexity therefore gives
no decrease in $F$. The first set now has $m_1=\alpha$.

With the assigned parts fixed, write $F_i=S_i\setminus A_i$.
To increase $\int q^2$, expand $q=m+\sum_i m_i\ind_{F_i}$ and use
\[
 \int_{F_i}m(x)\,dx\le\alpha|F_i|,\qquad
 |F_i\cap F_j|\le\min(|F_i|,|F_j|).
\]
Both bounds hold with equality when the $F_i$ are nested inside
$A_1$ with lengths $\alpha-m_i$. This is possible since $F_1$
is empty and Lebesgue measure is nonatomic.

\lead{Reducing the number of different lengths}
Write the remaining shares in decreasing order
$\alpha\ge y_1\ge\cdots\ge y_l\ge0$, with sum $1-\alpha$.
On the part of size $y_i$ outside $A_1$, $q=y_i$. On $A_1$,
$1-q$ is a sum of indicators of nested sets of lengths $y_i$
with weights $y_i$. Integrating on the two regions gives
\[
 L=2\sum_i y_i^2-\sum_i y_i^3-\sum_{i,j}y_i y_j\min(y_i,y_j)
   =2\sum_i y_i^2\Big(1-\sum_{j\le i}y_j\Big).
\]
For fixed $l$ maximize
$F=\sum_i y_i^2(c-2+2\sum_{j\le i}y_j)$ on this compact ordered
simplex. If two distinct lengths lie in $(0,\alpha)$, take adjacent
maximal constant blocks with these properties, of lengths $a>a'$
and multiplicities $r,s$. Fix $x=ra+sa'$ and put $P=c-2+2z$,
where $z$ is the sum of entries before the blocks. Their contribution
is the only varying part of $F$, namely
\[
 r a^2[P+(r+1)a]+s(a')^2[P+2x-(s-1)a'],\qquad a'=(x-ra)/s .
\]
As a polynomial in $a$ it has positive cubic coefficient
$r(r+s)(rs+s-r)/s^2$ and derivative $-rx^2/(r+s)$ at
$a=x/(r+s)$. Hence to the right of that point its derivative can
only change sign from negative to positive. This excludes an interior
maximum, whereas both directions of variation are feasible.

\lead{Choosing the number of parts}
All positive shares are now full or have one common residual length.
If every part is full, $\alpha$ is the reciprocal of an integer and
equality follows directly. Otherwise, let $f$ count all full parts
and put $r_0=1-f\alpha$. Then $1\le f\le b-1$ and the common length
$y$ is at most $r_0/(b-f)$, since at least $b=\lceil1/\alpha\rceil$
parts are needed. We obtain
\[
 F=(f-1)\alpha^2(c-2+f\alpha)
       +r_0 y[c-2+2(f-1)\alpha+r_0+y].
\]
This expression is convex in $y$. At $y=r_0/(b-f)$ all residual
supplements coincide. Redistributing this common supplement equally
among the full parts preserves $L$, giving $F\le0$ by
\eqref{eq:kappa}. At $y=0$ the expression is convex in $f$, and
it vanishes at $f=1$. If $b\ge3$ and $f=b-1$, the previously checked
endpoint $y=r_0$ adds $r_0^2(c-2\alpha)\ge0$ to the value at zero.
This proves the remaining endpoint bound and the lemma.
\end{proof}

\section{An upper bound independent of dimension}\label{sec:unrestricted}

\begin{theorem}\label{thm:upper}
If $k/N\to\lambda\in(0,1)$, then
\[
 \limsup_{N\to\infty}\frac{r^2}{r_k^2}\le\Gamma(\lambda)
\]
for any sequence of families with $r_k>0$, allowing the dimension
to depend arbitrarily on $N$.
\end{theorem}

We construct a joint law by gluing several local couplings at a
single random label. Moving the center from that label to the
weighted mean saves a squared norm. The gain depends on how the
local means correlate. Two choices of overlapping sets will give
complementary estimates of this gain.

\begin{proof}
Use $r_k$ as the unit of length. All pairwise Wasserstein distances
are at most $2$, so $r\le2$. Fix
$\alpha\in(0,\lambda)\setminus\{1/2\}$. Use the split weights $p$,
the $M$ labels and the experiment of Lemma~\ref{lem:sample} with
$a=\alpha$. Write $P_N,H_N$ for its $P,H$, so that
$H_N\le1+o(1)$ and $P_N=2H_N+o(1)$.

\lead{Gluing with a grouping}
Fix a grouping $(A_l,S_l)$ as in Section~\ref{sec:grouping}.
Draw the anchor $j,X_j$ as in Lemma~\ref{lem:sample}.
For each $i\ne j$ draw an independent uniform $x_i\in[0,1]$,
independently of the anchor. Put $T_l=\{i\ne j:x_i\in S_l\}$.
Conditional on the anchor and the sets, sample the local laws
on $T_l\cup\{j\}$ independently, each using the same $j,X_j$.
Each group separately has the law of the experiment in the lemma.
Write $Z_l$ for its $Z$. Retain for $i$ the sample from the unique
group with $x_i\in A_l$, and write $V_i$ for its displacement
from $X_j$, with $V_j=0$. Integrating over $X_j$ at fixed $j$
and fixed assignment gives each retained sample the required
marginal. By \eqref{eq:variance},
\begin{equation}\label{eq:glue-gain}
 r^2\le\E\sum_i p_i|V_i|^2-\E\tallbar{}\sum_i p_iV_i\tallbar{}^2
       =P_N-\E\tallbar{}\sum_l m_l Z_l\tallbar{}^2+o(1).
\end{equation}
In fact, conditional on $j,X_j$, the single set $T_l$ and its
sample, each of its labels is retained independently with probability
$m_l/\alpha$. Hence its contribution to the first expectation is
$m_lP_N$. Its contribution to the weighted displacement differs
from $m_l Z_l$ by a term of mean square at most $16\sum_i p_i^2$,
after integrating over $X_j$ and using the pair bound in Lemma~\ref{lem:sample}. Since $\sum_i p_i^2\le
\max_i p_i=o(1)$ and $H_N$ is bounded, summing over the fixed
number of groups proves the equality.

\lead{How correlations enter the gain}
For fixed $j,X_j$, expand $g(T)=\E[Z\mid j,X_j,T]$, with
$T=S\setminus\{j\}$ in the experiment of Lemma~\ref{lem:sample},
in the orthonormal basis
\[
 \chi_I(T)=\prod_{i\in I}\frac{\ind_{\{i\in T\}}-\alpha}
                         {\sqrt{\alpha(1-\alpha)}},
 \qquad I\subseteq [M]\setminus\{j\}.
\]
Independence gives orthogonality, and the number of functions is
the size of the sample space. Let $H_{N,s}$ be the sum of squared
norms of the vector coefficients of degree $|I|=s$, averaged
over the anchor. By orthogonality and conditional Jensen,
$\sum_{s\ge0}H_{N,s}\le H_N$. Put
\[
 z_{lt}=\frac{|S_l\cap S_t|-\alpha^2}{\alpha(1-\alpha)},\qquad
 C_s=\sum_{l\ne t}m_lm_t z_{lt}^{\,s},\qquad z^0=1 .
\]
For $l\ne t$, conditional on the anchor,
$\E[\chi_I(T_l)\chi_J(T_t)\mid j,X_j]=\ind_{\{I=J\}}z_{lt}^{|I|}$.
An unmatched centered factor has mean zero, and matched factors
contribute the correlation of the two indicators. The conditional
independence of the samples from different groups now gives
\begin{equation}\label{eq:gain-series}
 \E\tallbar{}\sum_l m_l Z_l\tallbar{}^2
      = D_* H_N+\sum_{s\ge0} C_s H_{N,s}.
\end{equation}
Only the diagonal uses all of $H_N$, including randomness that
remains after conditioning on $T$.

\lead{Combining two groupings}
The quantities $H_N,H_{N,s}$ depend only on the experiment for
one group. We combine two bounds from \eqref{eq:glue-gain} so
that every $H_{N,s}$ has a nonnegative coefficient in the gain.

First take the maximizing grouping from Proposition~\ref{prop:branches}
and reserve $C_s$ for its coefficients. Two full parts are disjoint.
Every other pair of distinct sets has intersection of length
$(b\alpha-1)/(b-1)$, equal to $v$ when $f=1$ and to $v/f$ when
$h=1$. This length is at most $\alpha^2$ since
$(1-\alpha)(1-(b-1)\alpha)\ge0$. Thus $-1<z_{lt}\le0$ for $l\ne t$,
as correlation $-1$ would require complementary sets and $\alpha=1/2$.
Expanding $\int q^2$ gives
\[
 D_f+C_1=\frac{\int q^2-\alpha^2}{\alpha(1-\alpha)}
        =1-\frac{L_f}{\alpha(1-\alpha)}.
\]

Next take one full part and $n$ equal residual parts of length
$y=(1-\alpha)/n<\alpha$. Each residual group adds the same portion
of the full part of length $\alpha-y$. Every pair of distinct sets
intersects in this portion, so the common correlation and the
coefficients in \eqref{eq:gain-series} are
\[
 z_n=1-\frac{1}{\alpha n},\qquad
 D^{(n)}=\alpha^2+\frac{(1-\alpha)^2}{n},\qquad
 C_s^{(n)}=(1-D^{(n)})z_n^s.
\]
Choose $n$ large enough that $z_n>0$ and $z_n\ge\max_{l\ne t}|z_{lt}|$
for the first grouping. For every $s\ge1$ we then have
$z_{lt}^s\ge z_{lt}z_n^{s-1}$ and hence $C_s\ge C_1z_n^{s-1}$.
Give the first bound weight
\[
 \theta_n=\frac{C_1^{(n)}}{C_1^{(n)}-C_1}\in[0,1]
\]
and the second weight $1-\theta_n$. This cancels the coefficient
of degree one and leaves all higher coefficients nonnegative.
Both degree-zero coefficients are nonnegative as well.
By \eqref{eq:glue-gain}, \eqref{eq:gain-series} and $P_N=2H_N+o(1)$,
\[
 r^2\le\big[2-\theta_nD_f-(1-\theta_n)D^{(n)}\big]H_N+o(1).
\]
First let $N\to\infty$ at fixed $n$, using $H_N\le1+o(1)$, then
let $n\to\infty$. Since $D_f-\alpha^2=\kappa(\alpha)L_f$, we obtain
\[
 \limsup_N r^2\le
 2-\alpha^2-\frac{(1-\alpha^2)(D_f-\alpha^2)}{1-\alpha^2-C_1}
 =1+\frac{1-\alpha^2}{1+\kappa(\alpha)\alpha(1-\alpha)}
 =\Gamma(\alpha).
\]
Letting $\alpha\uparrow\lambda$ and using continuity proves the
claim, including $\lambda=1/2$.
\end{proof}

\section{A matching construction in linear dimension}\label{sec:linear}

\begin{theorem}\label{thm:linear}
For $k/N\to\lambda\in(0,1)$ and each $\tau<\Gamma(\lambda)$, there
is a constant $C=C(\lambda,\tau)$ such that
\[
 \liminf_{N\to\infty}A^{\rm mix}_{N,k}(\lceil CN\rceil)>\tau .
\]
Finite uniform orbit measures and a comparison family of point masses suffice.
Each input can be supported on at most $\exp(CN)$ points, increasing
$C$ if needed.
\end{theorem}

Consider the bipartite incidence graph on the labels $[N]$ and
their $k$-subsets, with an edge $u\to S$ for $u\in S$.
Choose a root $o$. A representative $f_i$ of label $i$ is any
integer flow of divergence $\delta_i-\delta_o$. A difference
$z=f_i-f_j$ satisfies
\begin{equation}\label{eq:lin-flow}
 \sum_S z_{uS}=\ind_{u=i}-\ind_{u=j},\qquad
 \sum_u z_{uS}=0.
\end{equation}
A small group can route all its flows through a single set $S$
before continuing to $o$ along a common path. Our aim is to make
every such choice pairwise optimal, yet force a large average
cost when all labels select their representatives together.

There are exponentially many set vertices. We use only linearly
many coordinates by evaluating functions on a curve over a fixed
finite field. One group of coordinates
shows that an inexpensive difference has the same moments as a
short path. A second group charges
for disagreement between the sets selected at different endpoints.
To keep all local optima \emph{exactly} equal for different choices
of a common set, we first balance its encoding in each block of
coordinates separately.

Here is the role of the next three lemmas.
Lemma~\ref{lem:balanced-blocks} converts set membership to tables
of fixed block weight. Lemma~\ref{lem:lin-sparse} recovers the
endpoint data of inexpensive differences from a bounded number of
moments. Lemma~\ref{lem:lin-global} makes these data consistent
across pairs and applies the covering inequality. We then realize
the costs by rotations. A period independent of $N$ will suffice
because we compare integer energies separately at each point of the curve.

\subsection{Balanced tables}

Fix $0<10\varepsilon<\min(\lambda,1-\lambda)$. All parameters below,
except those explicitly growing with $N$, may be fixed in terms of
$\lambda,\varepsilon$.

\begin{lemma}\label{lem:balanced-blocks}
There exist positive integers $B,t,d,c$, with $B\mid d$, such that
\[
 \lambda+2\varepsilon\le\beta=t/B\le\lambda+3\varepsilon,\qquad
 1-\varepsilon\le c/d\le1-\varepsilon/2 .
\]
For all large $N$, one can partition the positions of an $m\times B$
table, $m=Nd/B$, into $N$ parts $I_u$ of size $d$ such that each
$k$-set $S$ admits a binary table $b_S$ with
\begin{equation}\label{eq:lin-table}
 \sum_{\ell=1}^B b_S(r,\ell)=t\quad(1\le r\le m),\qquad
 \sum_{(r,\ell)\in I_u} b_S(r,\ell)=c\quad(u\in S).
\end{equation}
\end{lemma}

\begin{proof}
Call each row a block. For $U\subseteq[N]$, let $n_r(U)$ count
its positions in block $r$. It suffices to arrange that
\begin{equation}\label{eq:lin-overflow}
 F(U):=\sum_r(n_r(U)-t)_+\le \varepsilon d|U|/2
                         \quad (|U|\le k).
\end{equation}
Indeed, send a flow from a source to each label $u$ with bounds
$[l_u,h_u]$ equal to $[c,c]$ on $S$ and $[0,d]$ elsewhere.
Each position gives a unit-capacity arc from its label to its block.
Each block must send $t$ units to the sink. The necessary and
sufficient cut conditions, for every $U\subseteq[N]$, are
\[
 \sum_{u\in U}l_u\le \sum_r\min(n_r(U),t),\qquad
 \sum_{u\in U}h_u\ge\sum_r(n_r(U)-B+t)_+ .
\]
To see this, close the network by a return arc carrying $mt$.
Subtracting the lower bounds and applying integral max-flow min-cut
requires that lower bounds entering any cut be at most upper bounds
leaving it. For a cut excluding the source, let $U$ be its labels
and minimize the outgoing contribution of each block over its two
possible placements. This gives the first inequality. For a cut
including the source, take $U$ to be the labels outside and maximize
the required inflow block by block, giving the second. In both cases
the choice of side for the sink cancels out. For the first inequality
apply \eqref{eq:lin-overflow} to $U\cap S$. For the second use
$(x-B+t)_+\le\beta x$ on $[0,B]$ and $h_u\ge\beta d$.
Integral arc values now give \eqref{eq:lin-table}.

Take $b_0=\lambda+2\varepsilon$. Choose $B$ large, with
$\beta=t/B$ in the prescribed interval, and then choose $d$ a
large multiple of $B$. Permute the $Nd$ label copies uniformly
among the table positions. Fix $U$ of size $1\le s\le k$ and put
$x=s/N\le\lambda+\varepsilon$ for large $N$. If \eqref{eq:lin-overflow}
fails, at least $j=\lceil\varepsilon xm/2\rceil$ blocks are overfull,
since each contributes at most $B$. In the union of any specified
$j$ blocks let $Y$ count positions from $U$. For $z\ge1$,
\[
 \E z^Y\le(1+x(z-1))^{jB}.
\]
Indeed, expand the product of $1+(z-1)\ind_{\{\text{position from }U\}}$
over the $jB$ positions. The probability that any $\ell$ specified
positions are all from $U$ is at most $x^\ell$ by sampling without
replacement. Taking $z=b_0/x$ gives
\[
 \Prob(Y\ge jb_0 B)\le
 \exp\{-jB[b_0\log(b_0/x)-b_0+x]\}.
\]
The bracket is at least $c_0\log(e/x)$ for a constant $c_0>0$
depending only on $\lambda,\varepsilon$. The ratio is continuous
and positive on $(0,\lambda+\varepsilon]$ and tends to $b_0$ at zero.
There are at most $(2e/(\varepsilon x))^j$ choices of blocks.
Choosing $B$ sufficiently large absorbs this factor into half
the exponent uniformly in $x$. The failure probability for $U$
is at most $(x/e)^{\varepsilon dc_0s/4}$. Take $d$ large enough
that $\varepsilon dc_0/4\ge3$. After summing over the
$\binom Ns\le(e/x)^s$ choices, the resulting bounds
$(s/(eN))^{2s}$ sum to $o(1)$ by domination by $e^{-2s}$.
An integer $c$ in the required range exists for large $d$.
This proves simultaneous feasibility.
\end{proof}

\subsection{Local integer costs at a fixed period}

Put $\alpha=\beta+2\varepsilon$, $\rho=\kappa(\alpha)$, and
$A_0=1+\rho\beta(1-\beta)$. Choose
\[
 T=\left\lceil 10^3(1+B/\rho)/\varepsilon\right\rceil,\qquad
 \eta=1/(10T),\qquad K=10^5/\varepsilon .
\]
Put $J=\lceil6B^3/(\varepsilon\rho)\rceil$.
We use a fixed field $\mathbb F_q$, $q=p^2$, with a prime
$p>100(T+d+B)$ chosen large enough that $(p-1)\eta/3>K+2$
and the period $P=Bp$ satisfies $P>4J/\varepsilon$. In particular
$J$ and $P$ are fixed before $N$ is chosen.
For every large $m$ there is a smooth projective geometrically
irreducible curve over this field of genus $g\le\eta m$ with at least
$(K+2)m$ rational points. Indeed, by Bertrand's postulate take
a prime $a$ between $\eta m/3$ and $\eta m$ distinct from $11,p$.
The modular curve $X_0(11a)$ has genus $a$ and at least
$(p-1)(a+1)$ rational points over $\mathbb F_{p^2}$
\cite[proof of Proposition~7]{bz57}.

Choose distinct rational points consisting of $Q$, block points
$P_1,\ldots,P_m$, and a set $\mathcal X$ of $\lceil Km\rceil$
test points. In the function field $F$ write $\mathcal L(jQ)$ for
functions with poles only at $Q$ of order at most $j$.
We use Riemann--Roch and the equality of the total degrees of
zeros and poles of a nonzero function \cite[Ch.~1]{st57}.
Write $\operatorname{ht}(v)$ for total pole degree, with
$\operatorname{ht}(0)=0$. Heights are subadditive under sums,
products and quotients with nonzero denominator, and
$\operatorname{ht}(v^a)=a\operatorname{ht}(v)$ for positive integers $a$.

Set $G=m+2g$ and $H=\lfloor m/T\rfloor$. Evaluation of
$\mathcal L(GQ)$ at the block points is onto, since subtracting
$\sum_rP_r$ from $GQ$ decreases the Riemann--Roch dimension by $m$.
Choose $a_{u\ell},g_{S\ell}\in\mathcal L(GQ)$ interpolating
\[
 a_{u\ell}(P_r)=\ind_{(r,\ell)\in I_u},\qquad
 g_{S\ell}(P_r)=b_S(r,\ell).
\]
Write $a_u,g_S$ for the corresponding vectors of length $B$.
Since $H\ge2g$ and $q^{H+1-g}\ge N$ for all large $N$, choose
distinct $h_u\in\mathcal L(HQ)$. Give the labels colors
$w_u\in\mathbb F_p$ with class sizes differing by at most one.

\lead{The two coordinate arrays}
At $x\in\mathcal X$ aggregate $z_{uS}$ over the integers into a
matrix $H_x^0$ with the indices
\[
 \text{row }(h_u(x),w_u,a_u(x)),\qquad \text{column }g_S(x).
\]
Include all possible row and column values, using zeros for empty cells.
At block $r$, for each $y\in\mathbb F_q$ put
\[
 d_{ry}=\sum_{u:h_u(P_r)=y}\sum_S z_{uS},\qquad
 B^0_{ry}=\sum_{u:h_u(P_r)=y}\sum_S z_{uS}\,b_S(r,\cdot),\qquad
 C^0_{ry}=B B^0_{ry}-t d_{ry}\ind .
\]
Here $\ind$ is the vector of ones. The entries of $B^0_{ry}$ sum to
$td_{ry}$. The arrays $(H_x^0)_x,(C^0_{ry})_{r,y}$ define an
integer linear map $L$, also defined on individual flows, with at most
\begin{equation}\label{eq:lin-size}
 |\mathcal X|q^{2B+2}+mqB=O_{\lambda,\varepsilon}(N)
\end{equation}
coordinates. Each integer will be represented on a circle of
period $P$. We must rule out inexpensive competitors created by
reducing the coordinates modulo this period.

\lead{Local bounds for residues}
Write $H_x,C_{ry}$ for the least absolute residues of $H_x^0,C^0_{ry}$
modulo $P$, with ties fixed arbitrarily. Define the integer energies
\[
 E_x=\min\{6,\norm{H_x}_F^2\},\qquad
 F_r=\min\{J,\textstyle\sum_y\norm{C_{ry}}^2\},
\]
using the Frobenius norm on matrices. These cutoffs limit the
amount we need to recover from a single point. Put
\begin{equation}\label{eq:lin-Q}
 Q_1=\frac1{|\mathcal X|}\sum_x E_x,\qquad
 Q_2=\frac{\rho}{mB^3}\sum_r F_r,\qquad
 Q_*(z)=Q_1+Q_2 .
\end{equation}
Only the arrays before reduction need to be linear.
Section~\ref{sec:rot} bounds the squared chord cost below by
$Q_*$ minus a small additive error.

For a difference of representatives, \eqref{eq:lin-flow} gives
zero column sums for $H_x^0$. The row sums are zero except for a
$+1,-1$ pair if the two endpoint rows differ. For $E_x<6$ these
identities hold over the integers for $H_x$ itself. Indeed, the sum
of absolute entries is at most the sum of squares, hence at most
five, and the congruences modulo $P$ then determine the sums.
In particular $E_x$ is always even, including at the cutoff.

If $F_r<J$, likewise $\sum_y\norm{C_{ry}}_1<J<P$. Each $C_{ry}$
has component sum zero, and $\sum_y C_{ry}=0$ as a vector, because
both identities hold before reduction. As $P=Bp$, we may put
\begin{equation}\label{eq:recover-block}
 B_{ry}=(C_{ry}+td_{ry}\ind)/B\in\mathbb Z^B,\qquad
 B_{ry}\equiv B^0_{ry}\pmod p .
\end{equation}
In particular, the entries of $B_{ry}$ sum to $td_{ry}$,
$\sum_y B_{ry}=0$ and
$F_r/B^2=\sum_y\norm{B_{ry}-\beta d_{ry}\ind}^2$.
These are local conclusions. We never require a single flow whose
integer image consists of all the least residues.

\lead{Pairwise minima}
Let $\theta_{ij}$ be the fraction of test points where the endpoint
row indices differ, and $\psi_{ij}$ the fraction of block points
where $h_i,h_j$ differ. Both are at least $1-1/T$ by the zero
bound for $h_i-h_j$. We claim that
\begin{equation}\label{eq:lin-min}
 Q_*(f_i-f_j)\ge 2\theta_{ij}+2\rho\beta(1-\beta)\psi_{ij}.
\end{equation}
A separating test point costs at least two units of $E_x$.
Equality requires exactly two nonzero entries, $1$ and $-1$ in a
common column. On a separating block with $F_r<J$, the two endpoint
vectors $B_{ry}$, after changing the sign at $j$, each have sum $t$.
An integer vector with this sum has squared norm at least $t$, with
equality exactly for binary vectors. Centering subtracts $t^2/B$.
Hence $F_r\ge 2Bt(B-t)$, also true at the cutoff since
$2Bt(B-t)\le B^3/2<J$. Equality forces binary endpoints and zero
elsewhere, so the absolute entries of the two corresponding $C_{ry}$
each consist of $t$ copies of $B-t$ and $B-t$ copies of $t$.

The path $i\to S\leftarrow j$ attains these minima simultaneously,
and gives zero at every nonseparating point. Thus at each point
the multiset of absolute residues is the same for every local
minimizer. This uses the fixed weight of \emph{each} block.

\subsection{Recovering sparse differences}

We next show how a small test cost determines information at
the block points. For $s\ge0$ use the vector moments
\[
 M_s=\sum_{u,S}z_{uS}h_u^s g_S\in F^B,\qquad M_0=0.
\]
In field expressions integer coefficients are reduced modulo $p$.
Since $p\mid P$, the matrix $H_x$ determines every $M_s(x)$
just as $H_x^0$ does. The moments are defined from the original
flows, so their additivity survives the nonlinear choice of residues.

\begin{lemma}\label{lem:lin-sparse}
Suppose $\norm{H_x}_F^2\le4$ on at least an $\varepsilon$ fraction
of the test points. There is a unique vector $W_{ij}$ indexed by
$F$ with at most three nonzero coefficients in $F^B$ and with
\begin{equation}\label{eq:lin-mom}
 M_s=\sum_{y\in F}y^s W_{ij}[y]\qquad(0\le s\le T+2).
\end{equation}
It has the form
\[
 W_{ij}=G_i e_{h_i}-G_j e_{h_j}+(G_j-G_i)e_v .
\]
Here $e_y$ denotes a formal basis vector. The endpoint coefficients
may initially depend on the pair. If the last term is present,
$v\ne h_i,h_j$ and $\operatorname{ht}(v)\le4m/T$.
At block points where the displayed indices are regular and
distinct, $G_i,G_j$ are regular.

If $w_i\ne w_j$ and $\norm{H_x}_F^2\le2$ on at least an
$\varepsilon$ fraction of test points, then $G_i=G_j$.
Their common vector is regular at every block point and gives a
binary table of weight $t$ in each block and weight $c$ on each
of $I_i,I_j$.
\end{lemma}

\begin{proof}
Uniqueness follows from the first six moments by a Vandermonde
matrix on the union of two supports, applied componentwise.
For existence, take the indicated points of cost at most four
and discard those where $h_i(x)=h_j(x)$, at most $H$ points.
On projecting the row index to $h_u(x)$ and summing over the other
indices, the following classification holds. Before projection the
column sums are zero and the only nonzero row sums are $1,-1$.
At cost at most four, the nonzero entries must be units in one or
two columns, each column containing opposite signs. In fact four
units in one column would give four nonzero row sums. In the
two-column case the directed arcs from positive to negative rows
form a path of length two, since the only imbalance is at the
endpoints. Projection can collapse the intermediate row into an
endpoint, leaving a single arc. Thus at each remaining point
\[
 M_s(x)=h_i(x)^s A-h_j(x)^s A'+v_x^s(A'-A),
\]
where $A,A'$ are the endpoint column vectors. For a single arc
$A=A'$ and the last term is omitted. Otherwise $A\ne A'$ and
the three row values are distinct.

The vector sequence
\[
 D_s=M_{s+2}-(h_i+h_j)M_{s+1}+h_i h_j M_s,
       \qquad 0\le s\le T
\]
eliminates both endpoints. Its components lie in
$\mathcal L((G+(s+2)H)Q)$. At each of the more than $1000m$
retained points it either vanishes for every $s$, or satisfies
\[
 D_s(x)=v_x^s(v_x-h_i(x))(v_x-h_j(x))(A'-A).
\]
If $D_0=0$ identically, every $D_s$ vanishes by counting zeros.
Matching $M_0=0$ and $M_1$ with $G_i=G_j=M_1/(h_i-h_j)$ gives
\eqref{eq:lin-mom} by the defining recurrence.

Otherwise take a component $\ell$ with $D_{0,\ell}\ne0$ and put
$v=D_{1,\ell}/D_{0,\ell}$. For $1\le s\le T$ the vector identity
\[
          D_s D_{0,\ell}=D_{s-1}D_{1,\ell}
\]
holds at every retained point, even at zeros of $D_{0,\ell}$.
Each side has poles only at $Q$ of order less than $10m$, so the
identity holds in $F$. Hence $D_s=v^sD_0$.
At a retained point where $D_{0,\ell}$ is nonzero, which exists by
the zero bound, $v$ equals $v_x$ and differs from the two endpoints.
Since $v^T=D_{T,\ell}/D_{0,\ell}$,
\[
 \operatorname{ht}(v)\le [2G+(T+4)H]/T\le 4m/T.
\]
Matching $M_0,M_1,M_2$ at the three positions gives
\[
 G_i=\frac{M_2-(h_j+v)M_1}{(h_i-h_j)(h_i-v)},\qquad
 G_j=-\frac{M_2-(h_i+v)M_1}{(h_j-h_i)(h_j-v)}.
\]
The proposed moments therefore have the same $D_0$ and the same
$D_s=v^sD_0$. Induction in the recurrence proves \eqref{eq:lin-mom}.
The denominators also give the asserted regularity.

Finally suppose the stronger two-entry hypothesis holds.
Write $\Phi(R)=\sum_{u,S}z_{uS}R(u,S)$ and set
\[
 G_{*,\ell}=\frac{\Phi(w_u g_{S\ell})}{w_i-w_j}\in\mathcal L(GQ).
\]
At the two-entry points the original endpoint rows are distinct
by color and $G_*$ gives their common column. Hence
$M_s=(h_i^s-h_j^s)G_*$ for $s\le T+2$ by counting zeros,
and uniqueness gives $G_i=G_j=G_*$. Reading the full row indices
at the same points gives
\begin{align*}
 \Phi(w_u g_{S\ell}^2)&=(w_i-w_j)G_{*,\ell}^2,\\
 \Phi(a_{u\ell}g_{S\ell})&=(a_{i\ell}-a_{j\ell})G_{*,\ell},\\
 \Phi(w_u a_{u\ell}g_{S\ell})&=(w_i a_{i\ell}-w_j a_{j\ell})G_{*,\ell}.
\end{align*}
Both sides lie in $\mathcal L(2GQ)$, so these too are identities.
At $P_r$ the input table is binary. The first identity gives
$G_{*,\ell}(P_r)^2=G_{*,\ell}(P_r)$, and the definition of $G_*$
gives component sum $t$ by \eqref{eq:lin-flow} and \eqref{eq:lin-table}.
Since $p>B$ this sum is exact over the integers.
If $n_i,n_j$ count the resulting ones on $I_i,I_j$, summing the
last two identities at all block points over $r,\ell$ gives
\[
 n_i-n_j=0,\qquad w_i n_i-w_j n_j=(w_i-w_j)c
                \quad\text{in }\mathbb F_p .
\]
Indeed every edge $u\to S$ has weight $c$ on $I_u$ in $b_S$.
As $p>d$ and $w_i\ne w_j$, both counts equal $c$.
\end{proof}

\subsection{From differences to a cover}

\begin{lemma}\label{lem:lin-global}
Every simultaneous choice of representatives satisfies
\[
 \frac{1}{N^2}\sum_{i<j}Q_*(f_i-f_j)
 \ \ge\ A_0+1-\alpha^2-O\bigl(\varepsilon+1/(\varepsilon N)\bigr),
\]
with an absolute implied constant for all sufficiently large $N$.
\end{lemma}

\begin{proof}
\lead{Making the endpoints consistent}
Join $i,j$ if their difference satisfies the first hypothesis
of Lemma~\ref{lem:lin-sparse}. A nonedge pays at least
$6(1-\varepsilon)$ in $Q_1$, since each capped test energy $E_x$ is even.
Repeatedly delete vertices of degree below $\varepsilon N$,
losing at most $\varepsilon N^2$ edges. Every remaining component
has diameter at most $3/\varepsilon$, since every third vertex
of a shortest path has a disjoint neighborhood from the other
selected vertices. In each component choose a root. Sum the
oriented $W_{ij}$ along a shortest path from $i$ to this root to
obtain $V_i$ with at most $9/\varepsilon$ positions. For every edge,
\[
 V_i-V_j=W_{ij}.
\]
Indeed $W_{ji}=-W_{ij}$ by uniqueness. The moments of the
discrepancy vanish by linearity in the flow differences around a
closed walk. Its support has size at most $18/\varepsilon+3<T$,
so Vandermonde inversion gives the identity.

Exclude edges with $V_j[h_i]\ne0$ or $V_i[h_j]\ne0$, at most
$9N/\varepsilon$ since the $h_i$ are distinct. Exclude also
same-color pairs, at most $N^2/(2p)+O(N)$. On every surviving
edge, $G_i=V_i[h_i]$ and $G_j=V_j[h_j]$. In particular each
depends on a single endpoint. For now consider just surviving
edges with $Q_*<6$.

\lead{Recovering integer coefficients}
Discard blocks where one of $h_i,h_j,v$ has a pole or two coincide.
Omit $v$ if absent, but always include both endpoints, even with zero coefficients.
Counting poles of $v$ and zeros of $v-h_i,v-h_j,h_i-h_j$ loses at most
$(4+5+5+1)m/T$ blocks. Also discard blocks with $F_r=J$.
Since $Q_*<6$ and $J\ge6B^3/(\varepsilon\rho)$,
\eqref{eq:lin-Q} bounds their number by $\varepsilon m$.
On the remaining blocks \eqref{eq:recover-block} gives
\[
 \sum_y\norm{B_{ry}-\beta d_{ry}\ind}^2
  =F_r/B^2<E_0,\qquad E_0=6B/(\varepsilon\rho),
\]
where the strict inequality uses $J-1<6B^3/(\varepsilon\rho)$.
Every nonzero $B_{ry}$ away from the
endpoints contributes at least one, so there are at most $E_0+2$
nonzero vectors. Every entry has absolute value at most
$\sqrt{E_0}+1<p/2$. Reducing the integer coefficients modulo
$p$, evaluation of \eqref{eq:lin-mom} gives
\[
 \sum_{y\in\mathbb F_q} y^s\overline{B_{ry}}=
 \sum_{\xi\in\supp W_{ij}}\xi(P_r)^s W_{ij}[\xi](P_r)
      \qquad(0\le s\le T+2).
\]
At most $E_0+5<T$ positions occur on both sides together.
Vandermonde inversion therefore identifies the coefficients. In particular,
$\overline{B_{r,h_i(P_r)}}=G_i(P_r)$ and
$-\overline{B_{r,h_j(P_r)}}=G_j(P_r)$.
Their small integer lifts are unique.

\lead{Rounding the block vectors}
For each vertex separately, evaluate $G_i$ on each block.
When all components lift to integers of absolute value below
$p/2$ with sum $t$, round this vector $b$ to a nearest binary
vector $u$ of weight $t$ in $\ell_1$, with a fixed tie rule.
Otherwise, including at poles or unused vertices, choose a fixed
binary vector of weight $t$. The resulting set $U_i$ of positions
has density $\beta$. For every eligible $b$,
\begin{equation}\label{eq:lin-round}
 \norm{b-u}_1\le\sum_\ell b_\ell(b_\ell-1)=\norm b^2-t.
\end{equation}
Indeed, let $R_+$ be the total excess above one and $R_-$
the total absolute negative mass. Replacing positive entries by
ones and the others by zeros, then adjusting $|R_+-R_-|$ bits, costs
$2\max(R_+,R_-)$, bounded by the displayed sum.

On each remaining block the two signed endpoint lifts $b_i,b_j$
are eligible. Each endpoint contributes $B\beta(1-\beta)$ plus
its excess $\norm b^2-t$ to $F_r/B^2$.
Since $\sum_y B_{ry}=0$ by \eqref{eq:recover-block}, the other positions
together contribute at least $\norm{b_i-b_j}_1$ by integrality.
By \eqref{eq:lin-round} and the triangle inequality the total
is at least $2B\beta(1-\beta)$ plus the number of differing bits
in the rounded rows. This bound is at most $3B/2$ per block.

Identify the $mB$ positions with equal subintervals of $[0,1]$
and use $|\cdot|$ for length. Accounting for all discarded blocks gives
\begin{equation}\label{eq:lin-round-cost}
 Q_2\ge 2\rho\beta(1-\beta)+\rho|U_i\triangle U_j|-O(\varepsilon).
\end{equation}

\lead{Enlarging the sets}
Let $A_i$ be the region occupied by $I_i$, of length $1/N$.
From the edges under consideration keep temporarily only those
satisfying the stronger two-entry hypothesis of
Lemma~\ref{lem:lin-sparse}. Throughout each nontrivial component
the sets $U_i$ are identical and $|A_i\setminus U_i|\le\varepsilon/N$
for every vertex there. Adjoin the regions of all its vertices to
the common set, adding at most $\varepsilon$ in length, and extend
to a common set $S_i$ of length $\alpha$. At an isolated vertex
adjoin its own $A_i$ to $U_i$ and extend likewise, possible since
$1/N<2\varepsilon$. Thus $U_i\subseteq S_i$ and
$|S_i\setminus U_i|=2\varepsilon$ for every vertex.

Returning to all the edges under consideration, $S_i\ne S_j$
forces $Q_1\ge4(1-\varepsilon)$ by evenness. Otherwise use
$Q_1\ge2\theta_{ij}$. Together with \eqref{eq:lin-round-cost} this gives
\[
 Q_*(f_i-f_j)\ge 2A_0+2\ind_{S_i\ne S_j}
                 +\rho |S_i\triangle S_j|-O(\varepsilon).
\]
Since $2A_0\le5/2$ and $\rho\le1$, the positive terms sum to at most
$11/2$. Thus the inequality with its $O(\varepsilon)$ error also
holds for costs at least six and for original nonedges. Only
$O(\varepsilon N^2+N/\varepsilon)$ exceptional pairs remain.
Put $A_S=\bigcup_{i:S_i=S}A_i$, $m_S=|A_S|$ and $w=\sum_S m_S\ind_S$.
Summing over unordered pairs and dividing by $N^2$ gives
$A_0(1-1/N)$ from the baseline and $\rho\int w(1-w)$ from the
symmetric differences. Thus the lower bound is
\[
 A_0+1-\sum_S m_S^2+\rho\int_0^1 w(1-w)
               -O\bigl(\varepsilon+1/(\varepsilon N)\bigr).
\]
Lemma~\ref{lem:cover} applies to this partition since $A_S\subseteq S$,
and proves the claim.
\end{proof}

\subsection{Rotations of fixed period}\label{sec:rot}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Use the integer map $L$ of \eqref{eq:lin-size} with $n$ coordinates.
For a test coordinate put $\sigma_a=|\mathcal X|^{-1/2}$ and for
a block coordinate put $\sigma_a=(\rho/(mB^3))^{1/2}$.
Represent an integer $b$ in coordinate $a$ by the angle $2\pi b/P$
on a circle of radius $P\sigma_a/(2\pi)$. This gives points
in $\R^{2n}$. The images of integral circulations under $L$ modulo
$P$ form a subgroup of $(\mathbb Z/P\mathbb Z)^n$ acting by rotations.
Use the uniform law on the orbit of one representative for each label.
Every point of this orbit comes from an actual representative, by
adding the circulation producing the rotation. Each orbit has size
at most $P^n=\exp(O_{\lambda,\varepsilon}(N))$.

\lead{A bound independent of the number of coordinates}
The unscaled chord length at residue $u$ is
$d_P(u)=(P/\pi)|\sin(\pi u/P)|$. For a vector of least absolute
residues and $R\in\{6,J\}$ we have
\begin{equation}\label{eq:chord}
 \min\{R,\textstyle\sum_a u_a^2\}-\varepsilon
 \le\sum_a d_P(u_a)^2\le\sum_a u_a^2 .
\end{equation}
Indeed $d_P$ is increasing on $[0,P/2]$. Apply
$\sin x\ge x-x^3/6$ at $x=\pi\min(|u_a|,\sqrt R)/P$ to get
\[
 d_P(u_a)^2\ge
 (1-\pi^2R/(3P^2))\min(u_a^2,R).
\]
The sum of the truncated squares dominates the truncated sum
and $\pi^2R^2/(3P^2)<\varepsilon$. The upper bound follows from
$|\sin x|\le |x|$.

\lead{Exact agreement despite the chord approximation}
Apply \eqref{eq:chord} separately at each test point and each block.
There the minimum integer energy from \eqref{eq:lin-min} lies
strictly below the cutoff. Any larger energy is at least one unit
higher, so even its chord cost exceeds the chord cost of a path
through a common set, since $\varepsilon<1$. At equality all absolute
residues have the same multiset as on that path, giving exactly the
same chord cost. For any group of at most $k$ labels choose a single
$k$-set containing them and follow each incidence edge by the same
path to $o$. This attains every pair minimum at once. Common random
rotation gives the corresponding coupling.

For comparison, fix a single $k$-set $S_0$ and use point masses
at the circle images of formal single edges $(i,S_0)$, even for
$i\notin S_0$. The two coordinate formulas apply to such edges.
Each pair has exactly the absolute coordinate multisets of a path
through a common set, since every block of $b_{S_0}$ has weight $t$.
Each point has squared distance at most $A_0$ from the point of all
zero angles, since chords do not exceed arc lengths. This family has
positive radius by the separating test points. Its orbits under the
trivial group are singletons. Proposition~\ref{prop:orbit} now gives
equality of the entire mixture records.

For any two representatives the squared distance of their images
is at least $Q_*(f_i-f_j)-\varepsilon(1+\rho/B^3)$ by summing
\eqref{eq:chord} with the indicated scales. This holds on every
tuple of orbit points. Average with weights $1/N^2$ over pairs,
then integrate over any coupling. By Lemmas~\ref{lem:lin-global}
and~\ref{lem:variance} the squared radius on the orbit side
is at least $A_0+1-\alpha^2-O(\varepsilon+1/(\varepsilon N))$.
Translate and rescale both families and the comparison center
together into the unit cube. This preserves all ratios and
equalities, since centers may be projected onto the cube.
By \eqref{eq:lin-size} the dimension is at most $C_{\lambda,\varepsilon}N$.
Padding with zeros, we obtain
\[
 \liminf_N A^{\rm mix}_{N,k}(\lceil C_{\lambda,\varepsilon}N\rceil)
 \ge 1+\frac{1-\alpha^2}{1+\kappa(\alpha)\beta(1-\beta)}
             -O(\varepsilon).
\]
Both $\alpha$ and $\beta$ tend to $\lambda$ as $\varepsilon$
decreases to zero. By continuity of $\kappa$, choose a fixed
$\varepsilon$ so the right side exceeds $\tau$. The constants in
both bounds can depend on this choice.
\end{proof}

\section{The threshold and the cost of projection}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:variance} the mixed ambiguity is bounded by $B$.
Both quantities are nondecreasing in the dimension by adding zero
coordinates. Formula \eqref{eq:variance} preserves the radii under
this operation. For $3\le D=o(N)$ the bounds in
Theorems~\ref{thm:small} and~\ref{thm:low} coincide in the limit.
Theorem~\ref{thm:upper} bounds the upper limit of $B$ for every
dimension sequence, by choosing families approaching the supremum.
If $D/N\to\infty$, Theorem~\ref{thm:linear} applies eventually at
each fixed target below $\Gamma(\lambda)$. Taking the supremum
over targets proves the second limit.

For $t>2-\lambda$, there exist $c,\eta>0$ such that
$B_{N,k}(D)\le t$ whenever $N$ is large,
$|k/N-\lambda|<\eta$ and $D\le cN$. Otherwise take successive
counterexamples with $N\ge j$, $D/N\le1/j$ and
$|k/N-\lambda|<1/j$ to contradict Theorem~\ref{thm:small}.
The other end of \eqref{eq:threshold} follows from
Theorem~\ref{thm:linear}, with a larger constant to absorb rounding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:support}]
For part~\textup{(i)}, fix $2-\lambda<s<t$ and choose
$\eta,\delta\in(0,1)$ small enough that
\begin{equation}\label{eq:margin}
 \frac{1-\eta}{1+\eta}
 \left(\frac{\sqrt t-\delta}{1+\delta}\right)^2>s .
\end{equation}
By the proof of Theorem~\ref{thm:main}, for some $a>0$ we have
$B_{N,k}(d)\le s$ whenever $d\le aN$ and $N$ is large.
Suppose each input has an approximation within $\delta r_k$ on
at most $\lfloor e^{cN}\rfloor$ sites. Write $r',r'_k$ for the
radii of the approximating family. The triangle inequality gives
$r'\ge r-\delta r_k$ and $r'_k\le(1+\delta)r_k$. In particular
$r'>0$, hence $r'_k>0$.

The union of the supports has size at most $Ne^{cN}$. By the
Johnson--Lindenstrauss lemma \cite{jl} there is a map into dimension
$d\le C_\eta\log(2Ne^{cN})$ preserving all squared distances on
this union within factors $1\pm\eta$. Choose $c>0$ so small that
$d\le aN$ for large $N$. The map is injective there, so every
coupling of the image laws lifts to one of the approximations,
and each coupling of the approximations pushes forward. For every
$p$, the optimal weighted pair cost is therefore preserved within
the same factors. Maximizing as in \eqref{eq:variance} preserves
both squared radii within these factors, with no need to project
a center. Translate and rescale into a cube, which leaves the ratio
unchanged. By \eqref{eq:margin} the resulting ratio exceeds $s$,
a contradiction. Only one family was projected in this argument.

For part~\textup{(ii)} use the families in Theorem~\ref{thm:linear}
with $\tau=t$. Its fixed period controls the supports and the
dimension simultaneously.
\end{proof}

A large ratio requires the input mass to spread over many directions.
We quantify this assertion for the original measures, without
assuming that a projection preserves the record.

\Needspace{10\baselineskip}
\begin{corollary}[Residual variance]\label{cor:variance}
Fix $2-\lambda<s<t<\Gamma(\lambda)$ and $k/N\to\lambda$.
For some $c=c(\lambda,s)>0$ and all large $N$, suppose that
$r^2>t r_k^2>0$. For any maximizer $p$ in \eqref{eq:variance}
and every affine subspace $L\subseteq\R^D$ of dimension at most
$\lfloor cN\rfloor$,
\begin{equation}\label{eq:resid}
 \sum_i p_i\int \operatorname{dist}(x,L)^2\,d\mu_i(x)
       >(t-s)r_k^2 .
\end{equation}
In particular the conclusion applies to the family with larger radius in
any pair with identical records and squared-radius ratio above $t$.
\end{corollary}
\begin{proof}
Let $\pi$ project orthogonally onto $L$. Projected measures have
local radius at most $r_k$ by contraction. Their full squared radius
is at most $s r_k^2$ by the preceding proof, using a similarity
into a cube of dimension $\lfloor cN\rfloor$. The case of zero
projected radius is immediate. For any law $\nu$ on $L$ with finite second moment,
\[
 W_2^2(\mu_i,\nu)=W_2^2(\pi_\#\mu_i,\nu)+
                 \int \operatorname{dist}(x,L)^2\,d\mu_i(x).
\]
Indeed the Pythagorean identity applies to every coupling, and a
projected optimizer lifts by conditioning on the projected point.
Use a center of the projected family as $\nu$ and apply
\eqref{eq:variance}. Centers outside the original cube can always
be projected back without increasing the cost. This proves
\eqref{eq:resid}. For the last assertion use $r_k^+=r_k^-\le r_-$.
\end{proof}

Equivalently, the sum of the covariance eigenvalues of the ordinary
mixture $\sum_i p_i\mu_i$ after the largest $\lfloor cN\rfloor$
exceeds $(t-s)r_k^2$. Indeed the best affine subspace passes
through the mean, and a projection of rank $d$ captures at most
the sum of the largest $d$ eigenvalues, attained on a span of corresponding eigenvectors.

\lead{Interpreting the ratio}
For a fixed nonconstant record let $l,u$ be the infimum and
supremum of the compatible radii. They are positive and finite by
the known value of $r_k$. The best estimate for two-sided
multiplicative error is $\sqrt{lu}$, with worst factor
$\sqrt{u/l}$. Over records the optimal factor is therefore
$(A^{\rm mix}_{N,k}(D))^{1/4}$. These are information bounds.
The construction does not give a polynomial-time reconstruction algorithm.

\lead{Finite checks}
The source includes a self-contained Python program after the
typeset text. It checks the grouping formulas, the cancellation of
correlations, small assigned covers, the four-label example, the
sampling identities and the flow certificates. It also tests the
subset maps in Corollary~\ref{cor:one-row}, small table problems,
moment recovery, integer rounding and the fixed-period estimates.
The proofs above are independent of these
computations.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{99}
\small\setlength{\itemsep}{2.5pt}
\bibitem{ac}
M.~Agueh and G.~Carlier.
Barycenters in the Wasserstein space.
\emph{SIAM J. Math. Anal.} \textbf{43} (2011), 904--924.
\doi{10.1137/100805741}.

\bibitem{ann}
A.~Andoni, A.~Naor and O.~Neiman.
Snowflake universality of Wasserstein spaces.
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) \textbf{51} (2018), 657--700.
\doi{10.24033/asens.2363}.

\bibitem{bz57}
S.~Ballet and A.~Zykin.
Dense families of modular curves, prime numbers and uniform symmetric tensor rank of multiplication in certain finite fields.
\emph{Des. Codes Cryptogr.} \textbf{87} (2019), 517--525.
\doi{10.1007/s10623-018-0560-8}.
Proposition numbering follows \href{https://arxiv.org/pdf/1706.09139}{arXiv:1706.09139}.

\bibitem{jl}
S.~Dasgupta and A.~Gupta.
An elementary proof of a theorem of Johnson and Lindenstrauss.
\emph{Random Structures Algorithms} \textbf{22} (2003), 60--65.
\doi{10.1002/rsa.10073}.

\bibitem{dd}
J.~Delon and A.~Desolneux.
A Wasserstein-type distance in the space of Gaussian mixture models.
\emph{SIAM J. Imaging Sci.} \textbf{13} (2020), 936--970.
\doi{10.1137/19M1301047}.

\bibitem{gkms}
F.~Galaz-Garc\'ia, M.~Kell, A.~Mondino and G.~Sosa.
On quotients of spaces with Ricci curvature bounded below.
\emph{J. Funct. Anal.} \textbf{275} (2018), 1368--1446.
\doi{10.1016/j.jfa.2018.06.002}.
Theorem numbering follows \href{https://arxiv.org/abs/1704.05428}{arXiv:1704.05428}.

\bibitem{isz}
Z.~Izzo, S.~Silwal and S.~Zhou.
\href{https://papers.neurips.cc/paper_files/paper/2021/hash/8346db44a721fa863ca38180638bad3d-Abstract.html}{Dimensionality reduction for Wasserstein barycenter}.
\emph{Advances in Neural Information Processing Systems} \textbf{34} (2021), 15582--15594.

\bibitem{la}
C.~T. Li and V.~Anantharam.
Pairwise multi-marginal optimal transport and embedding for earth mover's distance.
\href{https://arxiv.org/abs/1908.01388}{arXiv:1908.01388} (2019).

\bibitem{local}
Y.~Li.
\emph{Wasserstein Radii from Local Transport Costs}.
Manuscript (2026).

\bibitem{moameni}
A.~Moameni.
Invariance properties of the Monge--Kantorovich mass transport problem.
\emph{Discrete Contin. Dyn. Syst.} \textbf{36} (2016), 2653--2671.
\doi{10.3934/dcds.2016.36.2653}.

\bibitem{pz}
V.~M. Panaretos and Y.~Zemel.
\emph{An Invitation to Statistics in Wasserstein Space}.
Springer, Cham, 2020. \doi{10.1007/978-3-030-38438-8}.

\bibitem{pass}
B.~Pass.
Generalized barycenters and variance maximization on metric spaces.
\emph{J. Fixed Point Theory Appl.} \textbf{25} (2023), Paper No.~5.
\doi{10.1007/s11784-022-01015-x}.

\bibitem{st57}
H.~Stichtenoth.
\emph{Algebraic Function Fields and Codes}.
Second edition, Graduate Texts in Mathematics 254, Springer, 2009.
\doi{10.1007/978-3-540-76878-4}.

\bibitem{wang}
Y.~Wang, Y.~Li, Q.~Yang and H.~Ding.
\href{https://proceedings.mlr.press/v267/wang25be.html}{Finding Wasserstein ball center: efficient algorithm and the applications in fairness}.
In \emph{Proceedings of the 42nd International Conference on Machine Learning},
Proc. Mach. Learn. Res. \textbf{267} (2025), 63490--63515.

\bibitem{zol}
V.~Zolotov. Finite flat spaces.
\emph{Mathematika} \textbf{65} (2019), 1010--1017.
\doi{10.1112/S0025579319000263}.
\end{thebibliography}
\end{document}